\documentclass[11pt,a4paper,twoside,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,xcolor}
\usepackage[a4paper,left=26mm,right=26mm,top=26mm,bottom=27mm]{geometry}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{25,65,102}
\hypersetup{colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,
  bookmarksopen=true,bookmarksopenlevel=0,bookmarksdepth=2,
  pdftitle={Rouquier dimension of regular schemes},
  pdfauthor={Xianyu Hu and Maximilian Schimpf},
  pdfsubject={Generation of bounded derived categories of coherent sheaves}}
\theoremstyle{definition}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{remark}[lemma]{Remark}
\newtheorem{example}[lemma]{Example}
\numberwithin{equation}{section}
\newcommand{\sref}[1]{\ref{sec:#1}}
\newcommand{\stacks}[1]{\cite[Tag~\href{https://stacks.math.columbia.edu/tag/#1}{#1}]{Stacks}}
\title{Rouquier dimension of regular schemes}
\author{Xianyu Hu}
\address{Fakult\"at f\"ur Mathematik,
  Technische Universit\"at M\"unchen, M\"unchen, Germany}
\email{\href{mailto:xianyu.hu@tum.de}{xianyu.hu@tum.de}}

\author{Maximilian Schimpf}
\address[Maximilian Schimpf]{Shanghai Center for Mathematical Sciences, Fudan University, Shanghai, China}
\email{\href{mailto:maxschimpf@fudan.edu.cn}{maxschimpf@fudan.edu.cn}}

\thanks{Revised version. The proposed proofs require independent review.}
\thanks{\emph{AI disclosure.} This paper was largely generated by Astra~6.3.}
\begin{document}
\begin{abstract}
We propose a proof that the Rouquier dimension of a regular separated scheme of finite type over a field equals its Krull dimension. The proof uses a cyclic trace on a possibly singular compactification. For an arbitrary regular Noetherian scheme of finite dimension $d$, we obtain the upper bound $d^2+2d$ and construct integral separated examples with an ample line bundle attaining this bound in every positive dimension.
\end{abstract}
\maketitle

\vspace{18pt}
\section*{Introduction}
The Rouquier dimension of a triangulated category measures how many successive extensions are needed to generate it from a single object. For a nonempty Noetherian scheme $X$ we write
\[
  D(X)=D^b(\operatorname{coh}X),\qquad \rho(X)=\operatorname{Rdim}D(X).
\]
At each step we allow shifts, finite direct sums and direct summands. When $X$ is regular, restriction to affine opens and a lower bound of Mifune~\cite[Theorem~1.2]{M} give $\rho(X)\geq\dim X$. Orlov~\cite[Conjecture~10]{O} asks whether equality holds for smooth quasi-projective schemes over a field.

We propose the following answer, allowing an arbitrary ground field and dispensing with the quasi-projectivity hypothesis.

\begin{mainthm}\label{thm:field}
If $X$ is regular, separated and of finite type over a field, then
\[
  \rho(X)=\dim X.
\]
\end{mainthm}

For a smooth projective scheme, Serre duality detects a nonzero morphism by composing it with a suitable map and taking a trace. To use this idea on an open scheme we construct a cyclic trace on a compactification, which may be singular. A projective modification then allows us to test composites of ghosts. The construction does not require resolution of singularities.

Without the finite type hypothesis the two dimensions can differ. Our second result bounds this difference without assuming separatedness. The square in the bound comes from grouping ghosts into blocks. Each block of $d+1$ ghosts lowers a filtration on a Hom group by one step, and $d+1$ such steps suffice for vanishing.

\begin{mainthm}\label{thm:bound}
Every regular Noetherian scheme $X$ of finite dimension $d$ satisfies
\[
  d\leq\rho(X)\leq(d+1)^2-1=d^2+2d.
\]
\end{mainthm}

The upper bound is attained even among separated schemes admitting an ample line bundle.

\begin{mainthm}\label{thm:sharp}
For every $d\geq1$ there is an integral separated regular Noetherian scheme $X_d$ of dimension $d$ with an ample line bundle and
\[
  \rho(X_d)=d^2+2d.
\]
\end{mainthm}

The first four values are $3,8,15,24$. Each $X_d$ is an inverse limit of smooth projective schemes and is of infinite type over its field of global functions. Every candidate generator descends to a finite stage. A later double cover supplies a sequence of ghosts with nonzero composite for that particular generator.

\subsection*{Organization of the paper}
Section~\sref{layers} gives the common reductions and the ghost lemma. In Sections~\ref{group:models}--\ref{group:nilpotence} we prove a projective lemma for an arbitrary line bundle. The comparison in Section~\sref{recovery} is natural for transported maps. A homotopy and a change of coordinates give the two identities needed to use cyclicity. In Section~\ref{group:compact} we construct the trace for bounded coherent objects and prove Theorem~\ref{thm:field}.

The proofs of Theorems~\ref{thm:bound} and~\ref{thm:sharp} are independent of Theorem~\ref{thm:field}. Section~\ref{group:separated} proves the bound for separated schemes. In Sections~\ref{group:flag} and~\ref{group:pairing} we treat the general case. A flag of closed subsets determines several divisors at each step. Compatible powers of the divisors give maps of diagrams, and finite thickenings control the filtration on the pairing.

Section~\ref{group:tower} constructs the examples. The Koszul calculation in Section~\sref{separated} and Olander's generation theorem~\cite[Theorem~4]{Ol} give a direct upper bound. Descent of finite constructions allows us to prove the lower bound on a single double cover in Section~\ref{group:obstruction}.

\subsection*{AI provenance} 
All mathematical arguments and written exposition in this manuscript were generated through chatting with OpenAI's ChatGPT 6.3 Astra Pro. The authors directed the investigation, selected research questions and requested successive generalizations and critical examinations of the proposed proofs.

\subsection*{Conventions}
All schemes under consideration are nonempty. Dimension means Krull dimension. Tensor products and pullbacks of derived objects are derived unless we specify a complex computing them.

\section{Layers, ghosts and reductions}\label{sec:layers}

A layer $\langle G\rangle_1$ consists of retracts of finite sums of shifts of $G$. An object belongs to $\langle G\rangle_{a+1}$ if it is a retract of some $B$ in a triangle
\[
 A\longrightarrow B\longrightarrow C\longrightarrow A[1],
 \qquad A\in\langle G\rangle_1,\quad C\in\langle G\rangle_a .
\]
The octahedral axiom lets us regroup consecutive layers. To restore retracts at intermediate steps, add their complements and extend the connecting maps by zero. The least $r$ with $D(X)=\langle G\rangle_{r+1}$ for some $G$ is $\rho(X)$, with value infinity if no such $r$ exists.

A map $u$ is a $G$-ghost if $\operatorname{Hom}(G[j],u)=0$ for every $j\in\mathbb Z$.

\begin{lemma}[Ghost lemma]\label{lem:ghost}
A composite of $a$ ghosts kills every map from $\langle G\rangle_a$.
\end{lemma}

\begin{proof}
Given a map from $B$ as above, postcomposition with the first ghost kills its restriction to $A$, so the resulting map factors through $C$. Apply induction and pass to retracts.
\end{proof}

\subsection*{Converse in the finite case}
For a perfect $G$ on a proper scheme over a field and a bounded coherent $E$, take the evaluation onto $E$ from shifts of $G$ indexed by bases of the shifted Hom spaces. This is a finite sum by properness and perfection. The arrow from $E$ to the cone is a ghost by exactness of the shifted Hom sequences. Iterate $a$ times. The fibre of the composite has $a$ layers by the octahedral axiom. If the composite is zero, $E$ is a retract of that fibre. The same conclusion holds after applying any exact functor under which the composite becomes zero.

\subsection*{Common reductions}
On a Noetherian regular scheme $D(X)=\operatorname{Perf}(X)$~\stacks{08E0}. A regular Noetherian scheme is a finite disjoint union of integral components since each local ring is a domain. The dimension of a finite product of categories is the maximum, by projection and by taking a tuple of generators.

Restriction to an affine open is essentially surjective on bounded coherent categories~\stacks{0G48}. Mifune~\cite[Theorem~1.2]{M} proves the affine lower bound. Taking the supremum of the dimensions of affine opens yields $\rho(X)\ge\dim X$, including when the dimension is infinite. A regular zero-dimensional Noetherian scheme is a finite disjoint union of spectra of fields, so its Rouquier dimension is zero.

\section{The projective lemma and strict models}\label{group:models}
\subsection{Statement of the projective lemma}\label{sec:projective-lemma}

Let $Y$ be projective over $k$, let $H$ be any line bundle and let $d\ge1$. There is no regularity assumption on $Y$. Put $\mathcal S(E)=E\otimes H[d]$. Suppose we have linear functionals
\[
 t_E:\operatorname{Hom}(E,\mathcal S E)\longrightarrow k
 \qquad(E\in D(Y))
\]
which are cyclic, meaning $t_E(ba)=t_F(\mathcal S(a)b)$ for every $a:E\to F$ and $b:F\to\mathcal S E$.

\begin{lemma}[Projective lemma]\label{lem:projective}
There exists a perfect $G$ on $Y$ such that for every product $g:E\to F$ of $d+1$ successive $G$-ghosts in $D(Y)$ and every $v:F\to\mathcal S E$,
\[
 t_E(vg)=0.
\]
\end{lemma}
For smooth projective $Y$ of pure dimension $d$ one takes $H=\omega_Y$ and the Serre trace~\stacks{0FVU}. Perfect duality then forces $g=0$, which proves the desired upper bound by evaluation. On a general projective model we only need the displayed vanishing.

\subsubsection*{Strategy}
Represent the objects and arrows by finite free modules with an extra differential. A finite collection of tests makes each ghost homotopic, after changing coefficients, to a matrix that raises a filtration. Even after including the closing map $v$, each circuit then raises the filtration more than the grading allows. A long enough iterate is strictly zero.

Strictness matters. Factoring through the image of a strict matrix reduces its nilpotence exponent by one, so cyclicity gives zero trace by induction. We must therefore recover bounded coherent objects even from images, which need not be free. This is the reason for the recovery construction below.

The two groups of projective coordinates let us represent $H$ by a finite complex of nonnegative twists. This removes the need for positivity of the canonical bundle, cyclic covers, or resolution of singularities.

\subsection{Two sets of coordinates}\label{sec:coordinates}

Choose a line bundle $L$ so that $L$ and $L\otimes H$ are very ample. Embed $Y$ in $\mathbb P^{a-1}\times\mathbb P^{b-1}$ by these bundles, repeating coordinates if necessary to have $a,b\ge2$. Then $H=\mathcal O_Y(-1,1)$. Let $S=k[y_1,\ldots,y_n]$, $n=a+b$, with the first $a$ variables of degree $(1,0)$ and the others of degree $(0,1)$. Let $R=S/I$ for the bihomogeneous ideal of $Y$.

All constructions preserve the full internal bigrading. In numerical degree formulas $g$ is the sum of the internal degrees and $h$ is cohomological degree. A twist $(u,v)$ lowers $g$ by $u+v$. A shift $[j]$ lowers $h$ by $j$ and multiplies the differential by $(-1)^j$. Only $h$ contributes signs. When we specify that a generator has the degree of a variable or its opposite, this refers to both internal coordinates.

\subsubsection*{A section of sheafification}
Use the graded $R$-complex
\[
 F(E)=\bigoplus_{u,v\ge0}R\Gamma(Y,E(u,v)).
\]
Use a finite ordered \v{C}ech complex on standard affine charts, with the input degree first. On the chart where coordinates $y_i,y_j$ from different groups are both nonzero, the degree $(0,0)$ part after inverting $y_i y_j$ is the direct limit of $R\Gamma(Y,E(t,t))$ under multiplication by $y_i y_j$. This computes derived sections over the chart. The comparisons commute with further localization, giving a natural identification of the sheafification of $F(E)$ with $E$.

\subsubsection*{Finiteness}
The cohomology of $F(E)$ is bounded and finite over $S$. Indeed, on the ambient product each coherent sheaf has a finite resolution by sums of line bundles. Use ampleness to present it by two sums of sufficiently negative diagonal twists. Lift the section matrices to a bigraded module presentation and use graded Hilbert syzygy. Sheafification is exact and gives the desired resolution. For each line bundle the assertion follows from the projective space cohomology formulas and K\"unneth~\stacks{0BEC}. In each factor the nonnegative tail of degree-zero cohomology is finitely generated over its variables, and higher cohomology occurs in only finitely many twists. Apply this to the direct image of a coherent sheaf from $Y$ and then use truncations.

\subsection{A bounded differential graded resolution}\label{sec:resolution}

Choose a graded-commutative differential graded $S$-algebra $A$ with differential of bidegree $(0,1)$ and a quasi-isomorphism $A\to R$, such that
\[
 A=S\cdot1\ \oplus\ \bigoplus_{i=1}^e S a_i,\qquad
 (g,h)(a_i)=(\alpha_i,r_i),\quad r_i<0.
\]
Here $(g,h)$ suppresses the two components of the internal grading in favour of their sum. We still require all maps to respect the full grading. We make odd generators exterior, also in characteristic two.

\subsubsection*{Construction}
Start with $S$ and adjoin generators of degree $h=-1$ with differentials homogeneous generators of $I$. At each subsequent step kill the cohomology in the next negative degree by adjoining generators one degree lower, with differentials homogeneous cycles representing a finite generating set. Use polynomial generators in even degrees and exterior generators in odd degrees. Each cochain term is finite free over $S$, since all extra generators have negative cohomological degree. Finite generation at each step follows by Noetherianity. This gives a possibly infinite free resolution.

Quotient by all terms of degree below $-n$ and their differentials. These form a differential ideal because the algebra is nonpositive with degree-zero term $S$. The remaining term in degree $-n$ identifies with the image of the old differential into degree $-n+1$. It is the $n$th syzygy of $R$, projective by Hilbert's syzygy theorem. A finite graded projective over $S$ is graded free. Indeed, lift a homogeneous basis modulo the variables. Graded Nakayama gives a surjection from a finite graded free module. Projectivity makes reduction of its kernel exact, so this kernel reduces to zero and vanishes by graded Nakayama. This gives $A$.

\subsubsection*{Module models and roofs}
Restriction of scalars along $A\to R$ gives an equivalence of derived categories with inverse $-\otimes_A^{\mathbf L}R$~\stacks{09S5}. The same proof works with the internal bigrading by using free generators in arbitrary internal degrees. We use right modules. Every object with bounded cohomology finitely generated over $S$ has a strict model $M$ which is bounded and finite free over $S$.

Indeed take a bounded-above semifree $A$-resolution, finite in each degree. Starting at the top, add finitely many free generators to hit cohomology, then generators to kill the kernel and hit the next degree, continuing downwards. Noetherianity and boundedness of $A$ give the asserted finiteness. Truncate far below cohomology as above. The bottom term is projective by dimension shifting along more than $n$ exact steps. Nonpositivity ensures the action descends.

\subsection{The curved algebra}\label{sec:curved-algebra}

Introduce the tensor algebra $B=S\langle p_1,\ldots,p_e\rangle$, with central $S$ and free noncommuting letters of bidegrees $(-\alpha_i,1-r_i)$. The internal bidegree of each letter is the negative of that of the matching basis vector. Its word ideal is $J=(p_1,\ldots,p_e)$. Let $\tau=\sum_i a_i\otimes p_i\in A\otimes_S B$ have bidegree $(0,1)$. Use the signed tensor product throughout.

There are a unique $S$-linear derivation $d_B$ of bidegree $(0,1)$ and a unique $W\in B$ of bidegree $(0,2)$ satisfying
\begin{equation}\label{eq:curvature}
 \partial\tau+\tau^2=1\otimes W,\qquad
 \partial=d_A\otimes1+1\otimes d_B .
\end{equation}
Indeed the coefficient of $a_i$ determines $(-1)^{r_i}d_Bp_i$ and the unit coefficient determines $W$. The former uses only words of lengths one and two, the latter only length one. Applying $\partial$ gives
\[
 \partial^2\tau=1\otimes d_B W-[1\otimes W,\tau].
\]
Comparing coefficients gives $d_B W=0$ and $d_B^2=-[W,-]$ on generators and thus everywhere. Brackets denote graded commutators.

\subsubsection*{Right modules with curvature}
A right curved module $T$ here has a connection $D$ of bidegree $(0,1)$ satisfying
\[
 D(ub)=D(u)b+(-1)^{h(u)}u d_B b,\qquad D^2(u)=uW.
\]
Homogeneous right-linear maps satisfy $f(ub)=f(u)b$. Their differential is the signed commutator with the connections. It squares to zero because the curvatures agree. Strict maps are closed of degree $(0,0)$ and homotopies have degree $(0,-1)$. Shifts leave the right action unchanged.

Set $Q_A=A\otimes_S B$ with $D_Q=\partial+L_\tau$, where $L$ denotes left multiplication. It is a curved $(A,B)$-bimodule satisfying the left and right Leibniz rules. Indeed $\tau$ graded-commutes with $A$ and
\[
 D_Q^2=-[1\otimes W,-]+L_{1\otimes W}=R_{1\otimes W}.
\]
Here the last symbol denotes right multiplication. Set $T(M)=M\otimes_A Q_A$. Its underlying graded module is $M\otimes_S B$. Reduction modulo $J$ gives back the underlying $S$-complex of $M$.

\subsection{Projection and recovery of the action}\label{sec:projection}

For a curved module $T$ put
\[
 K(T)=\operatorname{Hom}_B(Q_A,T),\qquad
 d f=D_T f-(-1)^{h(f)}fD_Q .
\]
Use all bidegrees in this Hom. The right action $(fa)(u)=f(au)$ makes it a differential graded $A$-module. Indeed the bimodule identity for $Q_A$ gives the Leibniz rule, and the two right multiplications by $W$ cancel in $d^2$. This construction preserves homotopies by postcomposition.

\begin{lemma}[Projection]\label{lem:projection}
Suppose that the graded module $T$ embeds in a free right $B$-module, possibly of infinite rank. Evaluation at $1$ followed by reduction is a quasi-isomorphism of $S$-complexes
\begin{equation}\label{eq:projection}
 K(T)\longrightarrow T/TJ .
\end{equation}
\end{lemma}
\begin{proof}
The map is a chain map since $D_Q(1)=\tau$. It is surjective on graded modules. Write its kernel as $U\oplus V$, with $U$ the maps zero at $1$, and $V$ the maps zero at all $a_i$ with value at $1$ in $TJ$. The block $c:U\to V$ of the differential sends $f$ to the map with value
\[
 -(-1)^{h(f)}\sum_i f(a_i)p_i
\]
at $1$. This block is bijective with degree shift one. Indeed $TJ=\sum_i T p_i$, by removing the last letter of each nonempty word. The sum is direct and each right multiplication by $p_i$ is injective, as one sees in the ambient free module. Write the differential on the kernel as
\[
 d=\begin{pmatrix}a&u\\ c&b\end{pmatrix}.
\]
Then $ca+bc=0$ by $d^2=0$. Let $s$ be zero on $U$ and equal to $c^{-1}$ on $V$. The block identities give $ds+sd=1$, so the kernel is contractible.
\end{proof}

\subsubsection*{Recovery as an object with its action}
For $T(M)$ the unit of tensor and Hom is the natural differential graded $A$-linear map
\[
 M\longrightarrow K(T(M)),\qquad m\longmapsto(q\mapsto m\otimes q).
\]
Its composite with the projection~\eqref{eq:projection} is the identity, so the unit is a quasi-isomorphism. The projection is used only on $S$-complexes. The unit recovers the full $A$-action. The proof requires no finiteness hypothesis on ideals of $B$.

\subsection{Strict representatives of arrows}\label{sec:strict-arrows}

For each vertex $E$ choose a model $M$ of the restriction of $F(E)$ along $A\to R$ as in Section~\sref{resolution}. For any derived arrow between two models $M,M'$ use a roof
\[
 M\xleftarrow{\ a\ } P\xrightarrow{\ b\ }M'
\]
of strict differential graded $A$-maps with $a$ a quasi-isomorphism and $P$ also bounded finite free over $S$. Indeed take a semifree resolution of $M$ as in Section~\sref{resolution}. It computes derived maps out of $M$ since maps into an acyclic module can be contracted successively on the free generators. Both maps factor through a good truncation sufficiently far below both bounded targets. The truncation retains the quasi-isomorphism to $M$.

\subsubsection*{Inverting the left arrow}
The cone of $T(a)$ reduces modulo $J$ to a bounded acyclic complex of graded free $S$-modules. It has an $S$-linear homogeneous contraction. Lift that contraction to a right $B$-linear map $H$ of bidegree $(0,-1)$ on the cone, using the same matrix. For its connection $D$ set
\[
 Z=1-DH-HD.
\]
This is $B$-linear. It commutes with $D$ since $D^2$ is right multiplication by $W$. Its entries belong to $J$. Every letter has cohomological degree at least two, so a degree-zero matrix with these entries strictly lowers the cohomological degrees of the finite set of free generators. Thus $Z$ is nilpotent. The finite sum $H(1+Z+Z^2+\cdots)$ contracts the cone. A map with contractible cone is a homotopy equivalence, as also follows by taking the off-diagonal block of a cone contraction.

Choose a strict homotopy inverse and use $T(b)T(a)^{-1}$ with that choice as the representative. By the natural unit in Section~\sref{projection} its image under $K$ realizes the desired derived arrow. Reduction modulo $J$ gives the same arrow on underlying $S$-complexes in the derived category.

\subsubsection*{Tensor compatibility}
The same construction works with target $M\otimes_S C^\bullet[d]$ for any bounded complex of finite graded free $S$-modules. Its curved lift is $T(M)\otimes_S C^\bullet[d]$, by the graded interchange of the factors. On a tensor with a complex on the right, use the action $(u\otimes e)b=(-1)^{h(e)h(b)}ub\otimes e$. We identify $M\otimes_S C^\bullet[d]$ with $(M\otimes_S C^\bullet)[d]$ by sending $m\otimes e$ to $(-1)^{d h(m)}m\otimes e$ on homogeneous tensors.

\section{Filtered tests and transport of modules}\label{group:transport}
\subsection{Weights and test intervals}\label{sec:weights}

In the projective lemma only, $\rho$ without an argument denotes a weight. For a bihomogeneous element set $|u|=g(u)+(m/2)h(u)$. We call this its actual degree. Choose a positive even integer $m$ so large that
\[
 m>d+3,\qquad m/2\ge\max_i\alpha_i .
\]
Omit the second condition for an empty set of letters. Then $|p_i|\ge m/2$ for every letter. Set
\[
 \rho=(m-1)/2,\qquad q=1+dm/2,\qquad \ell=\lceil\rho\rceil .
\]
Since $(d+1)\rho-q=(m-d-3)/2>0$, we may choose an integer $L_0>0$ so large that $\lambda=1+1/L_0$ satisfies $(d+1)\rho>\lambda q$. Put
\[
 N=1+L_0,\qquad P_j=N^j,\qquad A_j=\lambda P_j-1/L_0
 \quad(0\le j\le\ell).
\]
Thus $A_j=1+N+\cdots+N^j$, so $A_0=1$ and $A_j=N A_{j-1}+1$.

\subsubsection*{A finite-dimensional algebra}
Let $C=S/(y_i^{P_\ell}\mid 1\le i\le n)$. Give each standard monomial its order
\begin{equation}\label{eq:order}
 \nu(y^\beta)=\sum_i\left(\beta_i+
           \sum_{j=1}^{\ell}\left\lfloor\frac{\beta_i}{P_j}\right\rfloor\right).
\end{equation}
For a linear combination use the smallest order present, and set $\nu(0)=+\infty$. The subspace $F^s C$ of order at least $s$ is a homogeneous ideal. The order of a nonzero product of monomials is at least the sum of the orders by the floor inequality. For $j<\ell$ the order of $y_i^{P_j}$ is $A_j$ by summing the geometric series.

Use all graded modules
\[
 Q_{s,t}=F^s C/F^t C,\qquad 0<t-s\le\ell,\quad s,t\in\mathbb Z .
\]
Only finitely many distinct nonzero intervals occur. The large last exponent will make every term lost upon passing to $C$ increase an auxiliary filtration by at least $\rho$ when we later lift the calculation to free modules.

\subsubsection*{Why the adjusted order is needed}
In passing from $y_i^{P_\ell-1}$ to $y_i^{P_\ell}$ all $\ell$ floor terms increase at once. This compensates for discarding the latter term in $C$. The estimates in Sections~\sref{estimates} and \sref{corrected-ghosts} make this precise.

\subsection{Representing the tests}\label{sec:tests}

Take a finite bigraded free resolution $L_Q$ over $S$ of an interval $Q$ from Section~\sref{weights}. For each $(u,v)\in\mathbb Z^2$ replace a basis summand $S(-i,-j)$ by $\mathcal O_Y(u-i,v-j)$ if $u\ge i$ and $v\ge j$, and by zero otherwise. Use the entries of the differential as sections. A nonzero entry out of a retained summand always lands in a retained summand. Denote the resulting complex by $C_{u,v}$. By the definition of $F$, interchanging the resolution and \v{C}ech factors with the tensor sign, we obtain
\begin{equation}\label{eq:test}
 (F(E)\otimes_S^{\mathbf L}Q)_{u,v}
 \simeq R\Gamma(Y,E\otimes C_{u,v}).
\end{equation}

Only finitely many pairs contribute. If $u$ is smaller than every first shift, the complex is zero. If $u$ is at least every first shift, localize at a variable of the first group. Since $Q$ has finite length, its localized resolution is a bounded exact complex of graded free modules, hence split exact. The homogeneous contraction preserves the cut by $v$ because its entries still have nonnegative second degree. It therefore restricts to a contraction on the corresponding charts of $Y$. Interchanging the two groups gives the same bounds for $v$.

Let $G$ be the finite direct sum of the duals $C_{u,v}^\vee$ for these intervals and pairs. A $G$-ghost gives zero on every cohomology group in every test.

\subsubsection*{Reduction of a ghost}
Write $M=S\otimes_k V$ and $M'=S\otimes_k V'$ for two finite free models. Reduce the lifted ghost modulo the word ideal, then reduce modulo the powers defining $C$. Denote the resulting map by $u$ and the differentials on $C\otimes V$ and $C\otimes V'$ by $D,D'$. They preserve the order filtration with all basis vectors given order zero. On every tested interval $u$ sends cycles to boundaries. Indeed the reduced map before passage to $C$ represents the underlying derived arrow by Section~\sref{strict-arrows}, and the free models compute the derived tensor.

\subsection{One homotopy for all short intervals}\label{sec:filtered-homotopy}

A map gains at least $b$ if it sends $F^s$ into $F^{s+b}$ for every $s$, rounding up to the next integer on the present filtered spaces.

\begin{lemma}\label{lem:filtered}
In the notation of Section~\sref{tests} there is a filtration-preserving $k$-linear map $H:C\otimes V\to C\otimes V'$ of bidegree $(0,-1)$ such that
\[
 u-D'H-HD\quad\text{gains at least }\rho .
\]
\end{lemma}

\begin{proof}
On $\operatorname{im}D$ split simultaneously the two finite decreasing filtrations $\operatorname{im}D\cap F^s$ and $D(F^s)$. Two filtrations on a vector space admit a common adapted basis. Indeed in each successive quotient for the first filtration take a basis adapted to the induced second filtration and lift it in the corresponding intersections. Induction along the first filtration proves simultaneous adaptation. Do this in each bidegree.

For each resulting vector $f$ choose a homogeneous preimage $e$ of largest possible order. The $e$ project to an adapted basis modulo $\ker D$ by the second filtration. Extend the $f$ to an adapted basis of $\ker D$ by the first filtration. Together this gives a basis adapted to $F$, consisting of pairs $e,f=De$ and single cycles. Each gap $\nu(f)-\nu(e)$ is nonnegative.

\subsubsection*{Short pairs}
Write $s=\nu(e)$ and $t=\nu(f)$. If $0<t-s<\rho$, the class of $e$ is a cycle in $F^s/F^t$. The test gives $H(e)\in F^s$ with $u(e)-D'H(e)\in F^t$. For $s=t$ take $H(e)=0$. In both cases set $H(f)=u(e)-D'H(e)$. The corrected map kills $e$ by construction, and on $f$ its value is
\[
 u(f)-D'H(f)-HD(f)=u(De)-D'u(e)=0 .
\]

\subsubsection*{Other vectors}
For any remaining vector $z$ of order $s$, the order of $Dz$ is at least $s+\ell$. The interval $[s,s+\ell)$ gives $H(z)$ of order at least $s$ with $u(z)-D'H(z)$ of order at least $s+\ell$. Choose the homogeneous component of the required degrees throughout. The resulting $H$ preserves the filtration, so $HDz$ also has this order. This proves the lemma. There is no reason for $H$ to be $S$-linear.
\end{proof}

\subsection{The diagonal}\label{sec:diagonal}

Use subscripts $x,y$ for copies of $S,A,B,W$. Set
\[
 K_0=k[x,y]\otimes\Lambda(\theta_{i1}),\qquad
 d\theta_{i1}=x_i-y_i,\qquad (g,h)(\theta_{i1})=(1,-1).
\]
The augmentation $\Delta$ sets $y=x$ and $\theta=0$. It is a quasi-isomorphism onto $S_x$ by the regular sequence of differences. Put $\mathcal R=K_0\otimes_{S_x}B_x$, with tensor derivation $d_{\mathcal R}$. Its square is $-[W_x,-]$.

\begin{lemma}[Diagonal lemma]\label{lem:diagonal}
In $A_y\otimes_{S_y}\mathcal R$ with total derivation $\partial$ there is a homogeneous element $\Theta$ of bidegree $(0,1)$ with positive $p_x$-word length, satisfying
\begin{equation}\label{eq:diagonal}
 \partial\Theta+\Theta^2=W_x,\qquad \Delta\Theta=\tau_x .
\end{equation}
Here and below units in tensor expressions may be implicit.
\end{lemma}

\begin{proof}
Filter by word length. The length-preserving part $\partial_0$ squares to zero since $W_x$ has length one. In each fixed length the kernel of $\Delta$ is acyclic for $\partial_0$. To see this, tensor the kernel of the Koszul augmentation over $S_y$ with $A_y$ and over $S_x$ with the fixed word-length component of $B_x$ with its linear differential. Both complexes used for tensoring are bounded finite free over their respective polynomial rings. Termwise flatness identifies the resulting complex with the kernel in question, and the finite filtrations by cochain terms preserve acyclicity.

Start with $\sum_i a_i(y)\otimes p_i(x)$. The defect $E=\partial\Theta+\Theta^2-W_x$ has positive length, vanishes on the diagonal and satisfies $\partial E=[E,\Theta]$ by direct expansion. If it starts in length $j$, that component is a $\partial_0$-cycle. Add a primitive of its negative in the augmentation kernel of length $j$. All alterations of smaller lengths are zero, and the diagonal value is unchanged. Homogeneous primitives exist since the differentials preserve internal degree.

This process terminates. Both $A_y$ and $K_0$ are bounded below, and each letter contributes at least two in cohomological degree. Thus lengths in degrees one and two are bounded. No completion of $B_x$ occurs.
\end{proof}

\subsection{Transporting a right module}\label{sec:transport}

Uniquely decompose the element $\Theta$ of~\eqref{eq:diagonal} as
\[
 \Theta=1\otimes c+\sum_i a_i(y)\otimes\phi(p_i).
\]
The assignments on the letters give an algebra homomorphism $\phi:B_y\to\mathcal R$ extending the given inclusion of $S_y$. We have $\Delta c=0$ and $\Delta\phi$ is the renaming $y\mapsto x$. Equating coefficients in the equation for $\Theta$ gives
\[
 d_{\mathcal R}\phi(u)+[c,\phi(u)]=\phi(d_{B_y}u),
 \qquad \phi(W_y)=W_x-d_{\mathcal R}c-c^2 .
\]
Indeed subtract the image of the defining equation for $\tau_y$. The correction at $a_i$ is $(-1)^{r_i}$ times the difference of the two sides of the first identity on $p_i$. The unit coefficient is the second identity. Derivation extends the first identity to all words.

For a right curved $B_y$-module $T$ take $T\otimes_{B_y,\phi}\mathcal R$. Its connection on pure tensors is
\[
 D(v\otimes u)= D_Tv\otimes u+
 (-1)^{h(v)} v\otimes (d_{\mathcal R}u+c u).
\]
The first identity is exactly the left $B_y$ connection rule needed for balancing. The operator on the second factor has square
\[
 (d_{\mathcal R}+L_c)^2u=uW_x-\phi(W_y)u .
\]
This cancels the curvature from the first factor except for right multiplication by $W_x$. The construction sends maps and homotopies to their tensor extensions.

\subsubsection*{Features used in the weight calculation}
For a graded free $T$ this is a free module over $\mathcal R$ on the original generators. With the original generators first, its connection matrix uses the old entries with $\phi$ applied, the diagonal term $c$ with a sign, and the coefficient derivation. The only extra variables used in $c$ and $\phi(p_i)$ are $x,y,\theta_{i1},p_x$. In particular neither the later powers nor their dual variables occur. The actual degrees of $c$ and $\phi(p_i)$ are $m/2$ and $|p_i|$, respectively.

\subsection{Powers of the coordinates}\label{sec:powers}

Put $t_{i0}=x_i$. Adjoin central even variables $t_{ij},\eta_{ij}$ to $B_x$ for $1\le i\le n$, $1\le j\le\ell$, with zero differential and bidegrees $(P_j,0),(-P_j,2)$ respectively. The internal degrees are the degrees of $y_i^{P_j}$ and its negative, respectively. All Koszul symbols below likewise have the full internal degrees determined by their differentials. Denote the resulting algebra by $B^+$. Put
\[
 b_{ij}=t_{i,j-1}^N-t_{ij},\qquad
 \Omega=\sum_{i,j}\eta_{ij}b_{ij}.
\]
We now use curvature $W_x+\Omega$. Extend $\mathcal R$ by the same variables with the relations $y_i^{P_\ell}=t_{i\ell}$ and put $z_{ij}=y_i^{P_j}$ for $0\le j\le\ell$. For $j>1$ add exterior variables $\theta_{ij}$ of bidegrees $(P_{j-1},-1)$, graded central, with
\[
 d\theta_{ij}=l_{ij}=t_{i,j-1}-z_{i,j-1}.
\]
This agrees with the earlier differential for $j=1$. Define
\[
 Q_{ij}^*=\sum_{k=0}^{N-1}t_{i,j-1}^{N-1-k}z_{i,j-1}^{k},\qquad
 c_{ij}=\eta_{ij}Q_{ij}^*-\eta_{i,j-1}
\]
with $\eta_{i0}=0$. Since $l_{ij} Q_{ij}^*=t_{i,j-1}^N-z_{ij}$ and $z_{i\ell}=t_{i\ell}$, the sum $\sum l_{ij}c_{ij}$ telescopes to $\Omega$.

Extend the transport in Section~\sref{transport} to this algebra using its differential. Add multiplication by the graded-central odd element $\sum c_{ij}\theta_{ij}$ on the coefficient factor with the tensor sign. Its square is zero and its differential is $\Omega$. The resulting module $P(T)$ over $B^+$ therefore has square right multiplication by $W_x+\Omega$. Maps and homotopies continue to extend, since odd multiplication graded-commutes with them.

If $T$ is free on a finite basis $v$, this is finite free over $B^+$ on
\[
 v\,y^\beta\theta_I,\qquad 0\le\beta_i<P_\ell ,
\]
where $I$ runs over ordered subsets of the exterior generators. Indeed the relations are monic in the $y_i$ and the exterior algebra is free. This is precisely the finite range used by the interval tests.

\subsection{Strict images}\label{sec:strict-images}

Consider right curved $B^+$-modules of curvature $W_x+\Omega$ that are finitely generated as graded modules and admit graded embeddings into finite free modules. The embeddings need not intertwine the connections. Take all strict maps between these objects. If $a:U\to V$ is such a map, its ordinary graded image is generated by the images of generators of $U$, embeds into a free module via $V$, and is stable under the connection because $D_Va=aD_U$. We call the resulting curved module the strict image of $a$.

Introduce exterior variables $\xi_{ij}$ of bidegree $(-P_j,1)$. On tensoring with their exterior algebra add the signed differential
\[
 \delta=\sum_{i,j}\big(\eta_{ij}\iota_{\xi_{ij}}-b_{ij}\varepsilon_{\xi_{ij}}\big).
\]
Here $\iota$ is contraction and $\varepsilon$ is wedge multiplication. Use the tensor sign for both operators and the right action $(v\otimes e)b=(-1)^{h(e)h(b)}vb\otimes e$. The even coefficients are central cycles. Thus $\delta^2=-\Omega$, cancelling the extra curvature. Denote the resulting module, restricted to $B_x$, by $T^\flat$. Define
\begin{equation}\label{eq:recovery}
 \Phi(T^+)=\text{sheafification of }
       K(T^\flat)\otimes_{A_x}^{\mathbf L}R_x .
\end{equation}
This construction is functorial on all strict maps. A homotopy extends across the exterior factor by the tensor sign convention. Postcomposition then gives a homotopy after applying $K$. Thus homotopic maps have equal images under $\Phi$.

\subsubsection*{Finiteness}
The module $T^\flat$ embeds in a possibly infinite free $B_x$-module. By Section~\sref{projection} the underlying cohomology of $K(T^\flat)$ can be computed on
\[
 (T^+/T^+J_x)\otimes_k\Lambda(\xi_{ij})
\]
with the induced connection and the opposite Koszul differential. Since $d_{B_x}J_x\subseteq J_x$ and $W_x\in J_x$, this is an ordinary complex. Its total graded module is finite over $S_x[t,\eta]$ and its differential is linear over this even polynomial ring. Hence its cohomology is finite over that ring. The anticommutators with exterior multiplication and contraction by $\xi_{ij}$ give multiplication by $\eta_{ij}$ and $-b_{ij}$, respectively. These elements therefore annihilate cohomology. As
\[
 S_x[t,\eta]/(\eta_{ij},b_{ij}\mid i,j)\simeq S_x ,
\]
the cohomology is finite over $S_x$ and bounded in $h$. The equivalence in Section~\sref{resolution} now gives bounded finite $R_x$-cohomology, so $\Phi$ takes values in $D(Y)$.

\subsection{Naturality of recovery}\label{sec:recovery}

For a finite graded free curved $B_y$-module $T$, write
\[
 \mathcal K(T)=\text{sheafification of }
 K(T_x)\otimes^{\mathbf L}_{A_x}R_x ,
\]
where $T_x$ denotes renaming the variables. We construct an isomorphism $\alpha_T:\Phi P(T)\xrightarrow{\sim}\mathcal K(T)$ natural in strict $B_y$-maps. For intermediate quotients we use $K((-)^\flat)$ directly, even without an embedding in a free module. Their finiteness follows from the comparisons.

Successively impose $\theta_{ij}=l_{ij}=0$. For the chosen pair write $\theta=\theta_{ij}$, $l=d\theta$ and $\varepsilon(u)=(-1)^{h(u)}u\theta$. The full connection satisfies
\[
 D\varepsilon+\varepsilon D=l,\qquad Dl=lD .
\]
All correction terms involving these exterior variables act by exterior multiplication. Only the differential of $\theta$ contributes to the first identity. In particular $lU+\varepsilon U$ is stable under $D$ on the current module $U$.

\subsubsection*{The kernel at one step}
On the kernel $lU+\varepsilon U$ of the quotient map define
\[
 s(lu)=\varepsilon u,\qquad s(\varepsilon u)=0.
\]
After substituting $y_i^{P_\ell}$ for $t_{i\ell}$, the equations $l_{ij}=0$ eliminate distinct variables $x_i,t_{i1},\ldots,t_{i,\ell-1}$. On each original generator, the remaining polynomial, word and exterior monomials form a $k$-basis. Thus $l$ acts injectively on $U/\varepsilon U$. If $lu=\varepsilon v$, then $u\in\varepsilon U$, so $\varepsilon u=0$. The prescriptions for $s$ agree on the intersection.

The tensor sign in $\varepsilon$ makes $s$ right $B^+$-linear. The commutator identities give $(Ds+sD)(lu)=lu$ and $(Ds+sD)(\varepsilon u)=\varepsilon u$. Tensoring with the opposite Koszul factor preserves the contraction. Since $Q_A$ is graded free over $B_x$, applying $K$ preserves surjectivity of the quotient map, and postcomposition with $s$ contracts its kernel. Each step therefore gives a quasi-isomorphism after recovery.

On the final quotient $y=x$ and $t_{ij}=x_i^{P_j}$. All $b_{ij}$ vanish, $\phi$ becomes renaming and $c$ becomes zero. The module is $T_x[\eta]$ and the remaining Koszul differential is $\sum\eta_{ij}\iota_{\xi_{ij}}$. For each pair, the kernel of projection to $\eta=\xi=0$ is contracted by $s(\eta u)=(-1)^{h(u)}u\otimes\xi$ and $s(u\otimes\xi)=0$, with $u$ free of the chosen $\xi$. Projecting one pair at a time gives $K(T_x)$ with no residual shift.

\subsubsection*{Naturality}
For a strict map $a:T\to T'$ over $B_y$, the map $P(a)$ is obtained by extension of scalars. It respects each quotient and the final Koszul projection. Thus
\begin{equation}\label{eq:naturality}
 \alpha_{T'}\Phi(P(a))=\mathcal K(a)\alpha_T .
\end{equation}
All comparisons commute with shifts. For a map homotopic to $P(a)$ we apply homotopy invariance of $\Phi$ in Section~\sref{strict-images} before using~\eqref{eq:naturality}.

\begin{remark}[Scope of naturality]\label{rem:naturality}
Even a nullhomotopic strict $B^+$-map can fail to preserve an augmentation kernel. Take $T=Q_A\oplus Q_A[1]$ with unit generators $e,f$ in degrees $0,-1$. On the basis of Section~\sref{powers} define $H_0(ey_1)=fy_1$ and set $H_0$ to zero elsewhere. Extend right $B^+$-linearly. Then $a_0=DH_0+H_0D$ is strict since $D^2$ is right multiplication by the curvature. If $\epsilon:P(T)\to T_x[\eta]$ is the quotient above, then
\[
 \epsilon(e\theta_{11})=0,\qquad
 \epsilon a_0(e\theta_{11})=-fx_1\ne0 .
\]
Indeed $D(e\theta_{11})$ equals $e(x_1-y_1)$ modulo terms containing $\theta_{11}$, and $H_0(ex_1)=0$.
\end{remark}

\section{Weights and nilpotence}\label{group:nilpotence}
\subsection{Weights of the additional operators}\label{sec:estimates}

Use $P(T(M))$ with the basis in Section~\sref{powers}. The auxiliary weight of each $v$ is zero, that of $y^\beta$ is $\nu(y^\beta)$, and the other weights are
\[
 w(t_{ij})=A_j,\qquad w(\eta_{ij})=m-A_j,\qquad
 w(\theta_{ij})=A_{j-1}-\rho,\qquad w(p_i)=|p_i|.
\]
Here $t_{i0}=x_i$ has weight one. Extend additively to coefficient monomials and basis factors. The gain of a matrix term is the coefficient weight plus target basis weight minus source basis weight. It adds under composition before cancellation. We use the same auxiliary weights for all shifted copies of a module.

\subsubsection*{Multiplication by powers}
Each step of multiplication by $y_i$ gains at least one. At the last exponent $y_i^{P_\ell}$ is replaced by $t_{i\ell}$. The gain then equals
\[
 A_\ell-\nu(y_i^{P_\ell-1})=1+\ell\ge\rho
\]
because all $\ell$ floor functions jump. Consequently every monomial multiplication lost upon reducing to $C$ gains at least $\rho$ in the enlarged module. Multiplication by $z_{i,j-1}$ gains at least $A_{j-1}$ even across the boundary. Indeed the floor formula extends to all nonnegative exponents and increases by exactly $A_\ell$ upon adding $P_\ell$.

\subsubsection*{Exterior terms}
In the connection the terms $l_{ij}\iota_{\theta_{ij}}$ gain at least $A_{j-1}-(A_{j-1}-\rho)=\rho$. For $j>1$ the terms $-\eta_{i,j-1}\theta_{ij}$ gain $m-\rho$. Each term in $\eta_{ij}Q_{ij}^*\theta_{ij}$ gains at least
\[
 m-A_j+(N-1)A_{j-1}+A_{j-1}-\rho=m-1-\rho=\rho .
\]
Thus each additional power costs one in this estimate through the recurrence for $A_j$, while the final boundary collects all $\ell$ increments.

\subsection{Correction of a transported ghost}\label{sec:corrected-ghosts}

Every monomial in $x,y,\theta_{i1},p_x$ acts with gain at least its actual degree. This follows term by term from Section~\sref{estimates} and
\[
 w(\theta_{i1})=1-\rho\ge 1-m/2=|\theta_{i1}|.
\]
It follows that $c$ in Section~\sref{transport} gains at least $m/2$ and $\phi(p_i)$ gains at least $|p_i|\ge m/2$. In an original $B_y$-matrix every other coefficient is a polynomial in $y$ of nonnegative degree. Thus a term containing a letter before transport gains at least $m/2$ after transport. In particular every transported map $P(a)$ induced by a strict $B_y$-map has nonnegative gain before the homotopy correction, with the original free generators assigned weight zero.

\begin{remark}\label{rem:weight}
The restriction to transported maps is essential. On a nonzero enlarged free module $U$, multiplication by the central cycle $\eta_{1\ell}$ defines a strict map
\[
 U(P_\ell,0)[-2]\longrightarrow U .
\]
The shifts make its degree zero. Its gain is $m-A_\ell<0$ since $\ell=m/2\ge3$ and $N\ge2$.
\end{remark}

\subsubsection*{Lifting the filtered homotopy}
Let $a:T(M)\to T(M')$ be a strict representative of a ghost as in Section~\sref{strict-arrows}. On the finite free basis of Section~\sref{powers} put
\[
 \widehat H(vy^\beta\theta_I)=H(vy^\beta)\theta_I ,
\]
where $H$ is the filtered linear homotopy in Section~\sref{filtered-homotopy} and we use the standard monomial representatives of $C$. Extend right $B^+$-linearly. The result has degree $(0,-1)$ and nonnegative gain. Replace $P(a)$ by
\begin{equation}\label{eq:corrected}
 \widetilde a=P(a)-D'\widehat H-\widehat H D
\end{equation}
using the full connections on the enlarged modules. Since $D'^2\widehat H=\widehat H D^2$, the new map is strict and homotopic to $P(a)$. The coefficients of $\widehat H$ on the basis are constants. On other inputs the two terms from the coefficient derivation cancel by the signed Leibniz rule.

\subsubsection*{Gain}
Every remaining matrix monomial of $\widetilde a$ gains at least $\rho$. All terms from letters or $c$ have this gain by the first paragraph. The new exterior operators have it by Section~\sref{estimates}. Among the original letter-free polynomial multiplications, every term crossing the last exponent has it as well. All other terms together give exactly the corrected truncated map from Section~\sref{filtered-homotopy}, tensored with the identity on the exterior factor. Its matrix has the required gain by Lemma~\ref{lem:filtered}.

\subsubsection*{Recovery after correction}
The map $\widehat H$ is required to be linear only over $B^+$. We make no assumption that $\widetilde a$ descends through the intermediate quotients of Section~\sref{recovery}. In $D(Y)$ we have
\begin{equation}\label{eq:ghost}
 \alpha_{T(M')}\Phi(\widetilde a)
 =\alpha_{T(M')}\Phi(P(a))
 =\mathcal K(a)\alpha_{T(M)} .
\end{equation}
The first equality in~\eqref{eq:ghost} uses the homotopy just constructed. The second uses naturality for the transported map. By the unit in Section~\sref{projection} and the choice of representative in Section~\sref{strict-arrows}, this recovers the original ghost.

\subsection{The closing twist}\label{sec:twist}

Let $C_y^\bullet$ be the following complex, distinct from the truncated ring $C$ in Section~\sref{weights}. Write $e_1,\ldots,e_a$ for a basis of $k^a$. In degrees $0\le j<a$ take
\[
 C_y^j=S_y(j,1)\otimes_k\bigwedge^{j+1}k^a,
 \qquad d_C=\sum_{i=1}^a y_i e_i\wedge(-).
\]
Sheafifying the full Koszul complex on the first group of coordinates gives a locally split exact complex. Its omitted term is $\mathcal O(-1,1)$. Thus $H\to\widetilde C_y^\bullet|_Y$ is a quasi-isomorphism.

All terms retained in $C_y^\bullet$ have nonnegative twists in both coordinates. For $u,v\ge0$, the component of $F(E(j,1))$ in degree $(u,v)$ is the component of $F(E)$ in degree $(u+j,v+1)$. This gives an inclusion into $F(E)(j,1)$, compatible with the sections $y_i$. Interchanging a \v{C}ech component of degree $p$ with a Koszul term of degree $j$ contributes the sign $(-1)^{pj}$. Applying $F$ to the resolution of $H$ and using these inclusions gives a natural map
\[
 F(E\otimes H[d])\longrightarrow
 (F(E)\otimes_{S_y}C_y^\bullet)[d].
\]
The inclusions become isomorphisms after localization and passage to degree $(0,0)$ on each chart, by cofinality of the nonnegative twists. Thus sheafification gives the preceding identification. For the closing map $v$ in Section~\sref{projective-lemma} use this comparison and Section~\sref{strict-arrows} to obtain a strict lift with target $(T(M)\otimes C_y^\bullet)[d]$, where $M$ is the starting model.

\subsubsection*{An operation on strict images}
For a strict object $U$ of Section~\sref{strict-images} define
\[
 \Psi U=(U\otimes_{S_x} C_x^\bullet)[d].
\]
Here $C_x^\bullet$ uses the $x$ variables. This operation preserves injections, finite generation and graded embeddings in free modules because each term is finite free over $S_x$. There is a natural isomorphism
\[
 \chi_U:\Phi\Psi U\xrightarrow{\sim}\mathcal S\Phi U .
\]
First interchange the complex with the opposite Koszul factor using the tensor sign. Next, $Q_A$ is finite graded free as a right module, so the comparison with $K$ is an isomorphism. In the direction from $K(U^\flat)\otimes C_x^\bullet$ to $K(U^\flat\otimes C_x^\bullet)$ it sends
\[
 f\otimes e\longmapsto
 \big(q\mapsto(-1)^{h(e)h(q)} f(q)\otimes e\big).
\]
Finally extend scalars, sheafify and invert the identification of $H$ with the sheafified Koszul complex. This gives $\chi_U$ on every strict image, without a freeness assumption on $U$.

\subsection{A change of coordinates}\label{sec:change-of-coordinates}

Abbreviate the starting module $T(M)$ to $T$ and put $T_C=(T\otimes_{S_y}C_y^\bullet)[d]$. The target of the transported closing map is $P(T_C)$, whereas the operation on strict images gives $\Psi P(T)$. To compare them, move the Koszul factor past a homogeneous transport coefficient $r$ by
\[
 (v\otimes e)\otimes r\longmapsto
 (-1)^{h(e)h(r)}(v\otimes r)\otimes e .
\]
Before the common shift the two connections are $D_0+\sum_i y_iE_i$ and $D_0+\sum_i x_iE_i$, respectively. Here $D_0$ is the transported connection on the first factor alone. Define
\[
 R_i(u\otimes e)=(-1)^{h(u)}u\theta_{i1}\otimes e,
 \qquad E_i(u\otimes e)=(-1)^{h(u)}u\otimes(e_i\wedge e).
\]
Here $e$ has exterior degree $j+1$ in the term $C^j$. The two operators are odd, with opposite internal degrees. Their product is a degree-zero right-linear map.

The exterior rules give anticommutation of all these operators. The connection rule gives
\[
 D_0R_i+R_iD_0=x_i-y_i,\qquad D_0E_i+E_iD_0=0 .
\]
The extra terms in Section~\sref{powers} act by exterior multiplication and contribute zero to the first anticommutator. Consequently
\[
 [D_0,R_iE_i]=(x_i-y_i)E_i,\qquad
 [E_j,R_iE_i]=0,\qquad (R_iE_i)^2=0 .
\]
The even operators $R_iE_i$ commute with one another, so
\[
 U_0=\prod_{i=1}^a(1-R_iE_i)
\]
is invertible with inverse $\prod_i(1+R_iE_i)$. Using $E_i^2=0$ in the commutator with each factor gives
\[
 (D_0+\textstyle\sum x_iE_i)U_0
   =U_0(D_0+\textstyle\sum y_iE_i).
\]
After the common shift this defines a strict isomorphism $U_0:P(T_C)\to\Psi P(T)$.

\subsubsection*{Compatibility with recovery}
Let $\kappa_T:\mathcal K(T_C)\xrightarrow{\sim}\mathcal S\mathcal K(T)$ be the tensor comparison of Section~\sref{twist} with $K$ applied to the renamed module. The two paths from $\Phi P(T_C)$ to $\mathcal S\mathcal K(T)$ satisfy
\begin{equation}\label{eq:twist}
 (\mathcal S\alpha_T)\,\chi_{P(T)}\,\Phi(U_0)
       =\kappa_T\,\alpha_{T_C}.
\end{equation}
Indeed each nonconstant term of $U_0$ contains an exterior factor $\theta_{i1}$. On passing to the final quotient with $y=x$ and $\theta=0$, the composite with $U_0$ is therefore the same projection as for $T_C$. The Koszul projection at $\eta=\xi=0$ commutes with the signed interchange above. Applying $K$ gives the sign $(-1)^{h(e)h(q)}$ on both paths. This proves the identity. Under the interchange in Section~\sref{strict-arrows}, the unit for $M\otimes C_y^\bullet$ sends $m\otimes e$ to $q\mapsto(-1)^{h(e)h(q)}(m\otimes q)\otimes e$. This is precisely the tensor comparison applied to the unit for $M$. Hence the closing arrow still recovers $v$.

\subsubsection*{Weight of the closing arrow}
Assign weight $j(\rho-1)$ to each basis vector in $C^j$, independently of the shift. Each $R_iE_i$ has gain zero, because $\theta_{i1}$ contributes $1-\rho$ and the change of exterior term contributes $\rho-1$. Before applying $U_0$, the closing arrow has nonnegative gain by the estimate for transported maps in Section~\sref{corrected-ghosts} and the nonnegative target weights. Its gain remains nonnegative after applying $U_0$.

\subsection{Strict nilpotence}\label{sec:nilpotence}

Put $U=P(T(M))$ and compose the $d+1$ corrected arrows with the closing arrow. This gives a strict map $h:U\to\Psi U$. By~\eqref{eq:ghost} and~\eqref{eq:twist}, under $\Phi U\simeq E$ we have $\chi_U\Phi(h)=vg$. Its matrix gains at least $(d+1)\rho$. Applying $\Psi$ to a map adds the same basis weights to source and target, so the gain is unchanged.

For a coefficient monomial $z$ of $B^+$ we have $w(z)\le\lambda|z|$. Indeed $\lambda|z|-w(z)$ is $1/L_0$ for $t_{ij}$ including $x_i$, and is nonnegative for each letter. For the variables of potentially negative actual degree we obtain
\[
 \lambda|\eta_{ij}|-w(\eta_{ij})
 =\lambda(m-P_j)-(m-A_j)=(m-1)/L_0>0 .
\]
A new basis factor $e$ from $C^j[d]$ has
\[
 |e|=j(m/2-1)-q,\qquad w(e)=j(\rho-1),
 \qquad w(e)-\lambda|e|\le\lambda q .
\]

The last inequality follows from $\rho-1\le\lambda(m/2-1)$. Let $B$ be the range of $w(u)-\lambda|u|$ over the finite original basis of $U$ (zero if $U=0$). Every surviving monomial of $h^{[l]}=\Psi^{l-1}(h)\cdots\Psi(h)h$ has total actual degree change zero. Subtract $\lambda$ times this change from its gain. The coefficient contributes at most zero, each added factor contributes at most $\lambda q$, and the original basis contributes at most $B$. Hence
\begin{equation}\label{eq:bound}
 l\big((d+1)\rho-\lambda q\big)\le B .
\end{equation}
The coefficient of $l$ in~\eqref{eq:bound} is positive by Section~\sref{weights}. Thus $h^{[l]}$ is the zero matrix for all sufficiently large $l$.

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:projective}]
For any admissible $U$ and strict $h:U\to\Psi U$ with $h^{[l]}=0$, we show by induction on $l$ that $t_{\Phi U}(\chi_U\Phi(h))=0$. The case $l=1$ is immediate. For $l>1$, factor through the strict image
\[
 U\xrightarrow{b}I\xrightarrow{i}\Psi U,\qquad h'=\Psi(b)i:I\to\Psi I .
\]
The object $I$ is admissible by Section~\sref{strict-images}. We have
\[
 \Psi^{l-1}(i)(h')^{[l-1]} b=h^{[l]}=0 .
\]
Since $b$ is surjective and $\Psi^{l-1}(i)$ is injective, $(h')^{[l-1]}=0$. Now apply $\Phi$. Cyclicity followed by naturality of $\chi$ gives
\[
 \begin{aligned}
 t_{\Phi U}(\chi_U\Phi(h))
 &=t_{\Phi I}\big(\mathcal S(\Phi b)\,\chi_U\Phi(i)\big)\\
 &=t_{\Phi I}\big(\chi_I\Phi(h')\big)=0 .
 \end{aligned}
\]
This uses the strict image only before recovery. Applying the result to the composite above gives $t_E(vg)=0$, as claimed in the projective lemma.
\end{proof}

\section{Compactification and cyclic traces}\label{group:compact}
\subsection{A uniform boundary exponent}\label{sec:boundary}

Let $X$ be integral, regular, separated and of finite type over $k$, of dimension $d>0$. Take the reduced closure of $X$ in a Nagata compactification~\stacks{0F41} to obtain an integral proper $Z$. The dualizing complex over $k$ restricts to $\omega_X[d]$ for a line bundle $\omega_X$. Indeed $X$ is Gorenstein~\stacks{0AWV}, so the restriction is locally a shifted line bundle. The shift is constant by integrality and equals $d$ by the normalization at the generic point~\stacks{0FVU}. This works over an imperfect field as well.

Extend $\omega_X$ to a coherent sheaf on $Z$. Take the reduced closure of $X$ in the relative projective scheme of its line quotients, then blow up the ideal of the reduced boundary. Both modifications are isomorphisms over $X$. On the resulting integral proper scheme, again denoted by $Z$, the tautological quotient gives a line bundle extending $\omega_X$ and the boundary is the support of an effective Cartier divisor $D$, possibly empty. Write $\mathcal W_Z$ for the dualizing complex of this new $Z$. Twisting the extension by $-nD$ for $n$ sufficiently large gives a line bundle $C$ and a map
\[
 \lambda:C[d]\longrightarrow\mathcal W_Z
\]
invertible on $X$. Indeed, clear denominators in the identification with $H^{-d}(\mathcal W_Z)|_X$, then use the canonical map from $H^{-d}(\mathcal W_Z)[d]$ since $\mathcal W_Z$ has no lower cohomology~\stacks{0FVU}.

\begin{lemma}[Uniform factorization]\label{lem:uniform}
There is a power $\sigma:A=\mathcal O_Z(-eD)\to\mathcal O_Z$ of the boundary section such that for every $I\in D(Z)$ one can factor
\begin{equation}\label{eq:factor}
 I\otimes A\xrightarrow{a_I}P_I\xrightarrow{b_I}I,\qquad
 b_Ia_I=\sigma_I,\qquad P_I\text{ perfect}.
\end{equation}
\end{lemma}
\begin{proof}
Write $\delta:\mathcal O_Z(-D)\to\mathcal O_Z$ for the inclusion. For $U,V\in D(Z)$ we have
\[
 \operatorname{colim}_n\operatorname{Hom}_Z(U(-nD),V)
       \simeq\operatorname{Hom}_X(U|_X,V|_X).
\]
Indeed $R\mathcal H\!om(U,V)$ is bounded below with quasi-coherent cohomology. On affines trivializing $D$, the colimit of its twists localizes at a local equation of $D$. A finite affine cover with affine intersections computes derived sections and filtered colimits are exact.

Since $Z$ is separated, quasi-compact, finite-dimensional and excellent, Aoki's theorem~\cite{Aok} gives $D(Z)=\langle J\rangle_r$ for some $J,r$. By~\stacks{09IQ}, $J|_X$ is a summand of $P|_X$ for some perfect $P$ on $Z$. Lift the splitting maps to $J(-aD)\to P$ and $P(-bD)\to J$ by the formula above. Twist the first map by $-bD$ and compose. The composite agrees with $\delta_J^{a+b}$ on $X$, hence after precomposing with a further power of $\delta$ it equals $\delta_J^{e_0}$ for some $e_0\ge a+b$. This factors through $P(-bD)$.

In $D(Z)/\operatorname{Perf}(Z)$ we have $\delta_J^{e_0}=0$. In a triangle $U\to V\to W\to U[1]$, suppose $\delta_U^a=\delta_W^b=0$ in this quotient. Then $\delta_V^b$ factors through $U$ since its composite to $W$ vanishes. Precomposing with the next $a$ powers gives zero by naturality of $\delta^a$ and $\delta_U^a=0$. Vanishing is preserved by shifts, finite sums and retracts. Thus $e=re_0$ works for all objects. A map zero in the quotient becomes zero after precomposition with a map whose cone is perfect, so factors through that cone by exactness. This proves the uniform factorization with $\sigma=\delta^e$.
\end{proof}

\subsection{The cyclic trace}\label{sec:cyclicity}

Write $L=C[d]$, $S_Z(I)=IA^2L$, and use juxtaposition for tensor products. For perfect $P$, contraction of $P^\vee$ with $P$ sends a map $P\to P\mathcal W_Z$ to a map $\mathcal O_Z\to\mathcal W_Z$. Composing with the duality trace~\stacks{0FVU} gives $\operatorname{Tr}_P$. Contraction is cyclic for degree-zero maps between perfect objects and unchanged by a common line bundle twist, by evaluation and coevaluation. For any $I\in D(Z)$ and $h:I\to S_Z(I)$ define
\begin{equation}\label{eq:trace}
 t_I(h)=\operatorname{Tr}_{P_I}
 \big((1\otimes\lambda)(a_I\otimes1_L)
       (1\otimes\sigma\otimes1_{A L})h b_I\big).
\end{equation}

\subsubsection*{Cyclicity without functorial choices}
For $u:I\to J$ and $v:J\to IA^2L$ form the maps
\[
 \begin{aligned}
  u_0&=(a_J\otimes 1_{A^{-1}})u b_I
        &&:P_I\longrightarrow P_J A^{-1},\\
  v_0&=(a_I\otimes\lambda)(v\otimes 1_{A^{-1}})(b_J\otimes 1_{A^{-1}})
        &&:P_J A^{-1}\longrightarrow P_I\mathcal W_Z .
 \end{aligned}
\]
Using $b_Ja_J=\sigma_J$ and naturality of multiplication by $\sigma$ gives $t_I(vu)=\operatorname{Tr}_{P_I}(v_0u_0)$. Rotate to $(u_0\otimes1_{\mathcal W_Z})v_0$ and tensor source and target by $A$. The resulting map on $P_J$ is
\[
 (a_J\otimes\lambda)(u\otimes1_{AL})(\sigma_I\otimes1_{AL})v b_J ,
\]
since $b_Ia_I=\sigma_I$. Its trace is $t_J(S_Z(u)v)$. Taking $u=1_I$ with two choices of factorization proves independence. For perfect $I$ we may take $a_I=\sigma_I$ and $b_I=1_I$, giving the ordinary trace after applying $\sigma^2\otimes\lambda$.

\subsection{Detection on a projective model}\label{sec:detection}

By Chow's lemma~\stacks{02O2} take the reduced closure of the common dense open in a quasi-projective modification of $Z$. This gives a proper birational map $f:Y\to Z$ with $Y$ integral and projective over $k$, since $Y$ is also proper over $k$. Put
\[
 B=Rf_*\mathcal O_Y,\qquad H=f^*(A^2 C).
\]
Proper coherence gives $Rf_*I\in D(Z)$ for $I\in D(Y)$. Via the natural projection formula $Rf_*(I\otimes H[d])\simeq S_Z(Rf_*I)$, define $t^Y_I(h)=t_{Rf_*I}(Rf_*h)$. Naturality and Section~\sref{cyclicity} give cyclicity.

\begin{lemma}[Trace calculation]\label{lem:calculation}
For perfect $E$ on $Z$ and $h:E\to E A^2 L$,
\begin{equation}\label{eq:calculation}
 t_{B\otimes E}(1_B\otimes h)
   =\operatorname{Tr}_E((1_E\otimes\sigma^2\otimes\lambda)h).
\end{equation}
\end{lemma}
\begin{proof}
Tensor the factorization for $B$ with $E$ to obtain one for $B\otimes E$. Define $\beta:A\to\mathcal O_Z$ by contracting the $P_B$ factor in
\[
 P_B A\xrightarrow{b_B\otimes 1_A}B A\xrightarrow{a_B} P_B .
\]
Evaluation and coevaluation for $P_B\otimes E$ are the successive ones for the two factors, with graded interchange. Contracting $P_B$ first thus gives
\[
 t_{B\otimes E}(1_B\otimes h)=
 \operatorname{Tr}_E((1_E\otimes\sigma\otimes\beta\otimes\lambda)h).
\]
On the dense open where $f$ is an isomorphism, $B=\mathcal O$, so cyclicity of contraction identifies $\beta$ there with $b_Ba_B=\sigma$. Both $\beta$ and $\sigma$ are maps of line bundles. They agree on all of $Z$ by integrality, proving the formula.
\end{proof}

\subsubsection*{Detection}
Let $g:E\to F$ be a map of perfect objects on $Z$ with $g|_X\ne0$. Set $m=d+1$ and $T_0=EA^{m+2}L$. Duality~\stacks{0FVU} applied to $F^\vee\otimes T_0$ gives the perfect pairing
\[
 \operatorname{Hom}_Z(F,T_0)\times
 \operatorname{Hom}_Z(T_0,F\mathcal W_Z)\longrightarrow k,
 \qquad (v,\gamma)\longmapsto\operatorname{Tr}_F(\gamma v).
\]
Take $\gamma=(g\otimes 1_{\mathcal W_Z})(1_E\otimes\sigma^{m+2}\otimes\lambda)$. Its restriction to $X$ is nonzero since the extra factors there are isomorphisms. Choose $v$ pairing nontrivially with $\gamma$. Cyclicity gives
\[
 0\ne\operatorname{Tr}_F(\gamma v)
   =\operatorname{Tr}_E((1_E\otimes\sigma^{m+2}\otimes\lambda)v g).
\]
Apply~\eqref{eq:calculation} to $EA^m$ and $h=v(g\otimes\sigma^m):EA^m\to S_Z(EA^m)$. Cancelling the common twist $A^m$ gives precisely this nonzero value for $t^Y_{\mathbf L f^*(EA^m)}(\mathbf L f^*h)$.

\subsection{Pullback of the ghost tests}\label{sec:pullback}

Apply Lemma~\ref{lem:projective} to $Y,H,d$ and the traces just constructed. Denote its perfect test object by $G_Y$. Factor multiplication by $\sigma$ on $K=Rf_*(G_Y^\vee)$ as
\[
 K A\longrightarrow P\longrightarrow K
\]
with $P$ perfect. The exponent in Section~\sref{boundary} was chosen uniformly on $D(Z)$, so it applies to $K$ even though $H$ had to be fixed before constructing $G_Y$.

Use the perfect test object on $Z$
\begin{equation}\label{eq:generator}
 G_Z=\bigoplus_{j=0}^{m-1}(P A^j)^\vee,\qquad m=d+1 .
\end{equation}
Suppose $E_0\to E_1\to\cdots\to E_m$ is a chain of $G_Z$-ghosts between perfect complexes, with arrows $g_i$ for $1\le i\le m$. Replace the $i$th arrow by
\[
 E_{i-1} A^{j+1}\xrightarrow{g_i\otimes\sigma} E_i A^j,
 \qquad j=m-i,
\]
and pull it back to $Y$. By the projection formula, testing $\mathbf L f^*E$ against shifts of $G_Y$ amounts to taking the cohomology of $R\Gamma(Z,K\otimes E)$. For the new arrow the induced map before applying $R\Gamma$ factors as
\[
 K A^{j+1}E_{i-1}\longrightarrow P A^j E_{i-1}
 \xrightarrow{1_{P A^j}\otimes g_i}P A^j E_i
 \longrightarrow K A^j E_i .
\]
The middle map induces zero on all hypercohomology groups by the summand $(PA^j)^\vee$ of $G_Z$. Thus each pullback is a $G_Y$-ghost.

Write $g=g_m\cdots g_1$. As $j$ decreases from $m-1$ to $0$, the modified arrows compose to $g\otimes\sigma^m:E_0 A^m\to E_m$. If $g|_X\ne0$, Section~\sref{detection} supplies $v:E_m\to E_0 A^{m+2}L$ such that the composite on $Y$ closed by $\mathbf L f^*v$ has nonzero trace. This contradicts Lemma~\ref{lem:projective}. Hence $g|_X=0$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:field}]
Begin the evaluation argument in Section~\sref{layers} at any perfect object of $Z$. The cones stay perfect and all sums are finite by properness. Restriction to $X$ kills the composite, giving a retraction from $m$ layers of $G_Z|_X$. Every object of $D(X)$ is perfect and extends up to a summand by~\stacks{09IQ}. This proves $\rho(X)\le d$. The opposite inequality in Section~\sref{layers} gives equality.
\end{proof}

\section{The upper bound for separated schemes}\label{group:separated}
\subsection{A projective modification of an affine chart}\label{sec:graph}

We now work with a regular Noetherian scheme of finite dimension $d\ge1$. The proof of Theorem~\ref{thm:bound} is independent of Theorem~\ref{thm:field}. By Section~\sref{layers} we can assume $X$ integral. We first prove $\rho(X)\le d^2+2d$ for separated schemes.

\subsubsection*{Graph construction}
Suppose $X$ separated. Given an affine open $U=\operatorname{Spec}A$, choose a finite affine cover $V_i=\operatorname{Spec}B_i$ of $X$. Each $U\cap V_i$ is affine and its ring is a quotient of $A\otimes_{\mathbb Z} B_i$ by the closed diagonal. This ring is of finite type over $B_i$ because the intersection is a quasi-compact open in $V_i$. Consequently finitely many $a_1,\ldots,a_N$ from $A$ suffice to generate all these rings over the corresponding $B_i$.

It follows by checking over the $V_i$ that the graph of these functions on $U$ is closed in $X\times\mathbb A^N_{\mathbb Z}$. Take its reduced closure
\[
 Y\subset X\times\mathbb P^N_{\mathbb Z},\qquad \pi:Y\to X.
\]
The projection is projective and birational. Indeed, over $U$ the graph is already closed in $U\times\mathbb P^N$, so $\pi$ is an isomorphism there. The dimension inequality~\stacks{02JU} gives $\dim Y\le d$ since the function fields agree. Let $L$ be the pullback of $\mathcal O(1)$ and $s$ the first homogeneous coordinate. The graph is closed in the affine chart $s\ne0$, so $Y_s=U$ via $\pi$. The coordinate sections generate $L$.

\subsubsection*{Bounding the number of layers}
We need a power of $L$ generated by $d+1$ sections. For a globally generated bundle on a Noetherian scheme, we can choose a section of a positive power avoiding any given finite list of points. Indeed map to projective space by the chosen generators. Discard any image point generalizing another, as nonvanishing at the latter suffices. For each remaining point choose a homogeneous form nonzero there and vanishing at all the others, using prime avoidance or products of forms. Raise to a common positive degree and add. Pulling back gives the required section.

\subsection{Generation through the modification}\label{sec:separated}

Apply the preceding avoidance argument to the generic points of the common zero set of the sections chosen so far. Its dimension drops at each step. After raising sections to a common power and adding zeros as needed, we get a quotient $E=\mathcal O_Y^{d+1}\to M=L^b$ with kernel $K$ locally free of rank $d$.

For $m\ge0$ the degree $m$ strand of the Koszul complex on $K$ inside $\operatorname{Sym} E$ resolves $M^m$. Its terms are
\[
 \bigwedge^i K\otimes\operatorname{Sym}^{m-i}E,\qquad 0\le i\le d ,
\]
where negative symmetric powers mean zero. Locally these are the Koszul relations for $d$ independent variables. Dualize the locally split resolution to obtain $M^{-m}$ in $d+1$ layers of fixed bundles. Thus every $R\pi_*M^{-m}$ belongs to $d+1$ layers of a fixed object on $X$ by proper coherence. Sum the generators over a finite affine cover.

\subsubsection*{Approximating any complex}
Given $F\in D(X)$, set $B=R\pi_*\mathcal O_Y$ and $E'=B^\vee\otimes F$. Here and below tensors and duals of complexes are derived. The object $B$ is perfect by regularity of $X$. Evaluation
\[
 R\pi_*L\pi^* E'\simeq B\otimes B^\vee\otimes F\longrightarrow F
\]
is an isomorphism on $U$. Every class of $H^q(U,F)$ lifts for some $m$ to a map $M^{-m}[-q]\to L\pi^* E'$ by localization at $s^b$. Indeed sections on $Y_s$ are the filtered colimit of twists under multiplication by $s^b$, also for derived sections by a finite affine cover. Push down and compose with evaluation.

For each $q$ choose finitely many generators of $H^q(U,F)$ over the affine coordinate ring and repeat on all charts. The resulting map $P\to F$ is surjective on cohomology sheaves, with $P\in\langle G\rangle_{d+1}$. Its cone is bounded coherent and the map from $F$ to that cone induces zero on cohomology sheaves. Repeat on the cones to obtain $d+1$ successive such arrows. Their composite is zero by Olander's theorem~\cite[Theorem~2]{Ol}. Its fibre contains $F$ as a summand and has $d+1$ layers of these approximations by the octahedral axiom. Hence $F\in\langle G\rangle_{(d+1)^2}$ and $\rho(X)\le(d+1)^2-1$ for separated $X$.

\section{Local tests and flags of closed subsets}\label{group:flag}
\subsection{An evaluation tower}\label{sec:evaluation}

Without separatedness the graph argument need not extend arbitrary classes on an affine chart. We use classes with support along a flag of closed subsets. Each block of $d+1$ ghosts will act trivially on the graded pieces of a filtration adapted to the flag. A filtration on the resulting Hom groups will then show that $d+1$ blocks suffice.

Put $\mathcal D=D^b_{\rm qc}(X)$, the category of objects with bounded quasi-coherent cohomology. We first allow arbitrary sums of shifts in a bounded range.

\begin{lemma}[Evaluation test]\label{lem:evaluation}
If every composite of $b$ successive $G$-ghosts in $\mathcal D$ starting at a perfect object is zero, for a fixed perfect $G$, then $D(X)=\langle G\rangle_b$.
\end{lemma}

\begin{proof}
Start with a perfect object and repeat the evaluation in Section~\sref{layers}, using one copy for every nonzero map from a shift of $G$. For $F\in\mathcal D$, the complex $G^\vee\otimes F$ is bounded and $X$ has finite cohomological dimension~\stacks{02UZ}. Thus only finitely many shift degrees occur at each step. The sums and cones stay in $\mathcal D$. Each arrow to the next cone is a ghost, so the initial object is a retract of the fibre of their $b$-fold composite. This fibre has $b$ layers of possibly infinite sums.

\noindent\emph{Reduction to finite sums.}\enspace
Perfect objects are compact in $D_{\rm qc}(X)$~\stacks{09M0}. A map from a compact object to such a tower factors through a finite tower of the same length. For one layer this is compactness. Otherwise write the tower as a triangle $A\to F\to B\to A[1]$ where $A$ is the first layer. Factor the map to $B$ through a finite tower $B'$ by induction. The boundary $B'\to A[1]$ lands in a finite subsum $A'[1]$ since $B'$ is compact.

The map to $B'$ lifts to the extension of $B'$ by $A'$, because its boundary vanishes after composing with a split inclusion. Map this extension to $F$ by a morphism of triangles. The difference from the original map factors through $A$, hence a further finite subsum. Add that subsum to the first layer. This proves the assertion by induction.

Apply this factorization to the section of the retraction and compose with the projection. We obtain the test.
\end{proof}

\subsection{A graph near a closed subset}\label{sec:local-graph}

Fix a finite affine cover $V_1,\ldots,V_l$ of $X$. Let $U\subset X$ be affine, and let $T\subset U$ be irreducible closed with generic point $\eta$ of height $c$. Assume $U\subset V_i$ whenever $\eta\in V_i$. We will apply this construction to a finite list of such pairs.

As in Section~\sref{graph} take the reduced graph closure $\pi:Y\to X$ for a finite list of functions on $U$. Require that the graph of $U$ be closed in $V_i\times\mathbb A^N$ whenever $\eta\in V_i$. Take the affine spaces over the integers. It suffices to include generators of $\Gamma(U,\mathcal O)$ over each such $\Gamma(V_i,\mathcal O)$, possible by the quasi-compact open immersion. Extra coordinates are allowed. Write $L,s$ as in Section~\sref{graph} with $L$ the hyperplane pullback, $s$ its first coordinate and $W=Y_s$. Then
\[
 \pi^{-1}U=U,\qquad W\cap\pi^{-1}V_i=U\quad(\eta\in V_i).
\]
Every open containing a specialization of $\eta$ contains $\eta$. Thus $\overline{\{\eta\}}$ in $X$ misses every other $V_i$. The displayed equalities now show that $T$ is closed in $W$. Write $Z$ for its closure in $Y$, so $Z\cap W=T$. The point $\eta$ has height $c$ in $Y$ and $\dim Y\le d$ by~\stacks{02JU}, hence $\dim Z\le r=d-c$.

\subsubsection*{Making arbitrary powers linear}
On $U$ take a tensor product $K_{\mathbf n}$ of $c$ two-term complexes. Each is a row in degrees $-1,0$ with entries powers of a fixed list of functions on $U$. Include all those functions among the graph coordinates. For each tuple of positive exponents there is a complex $J_{\mathbf n}$ on $Y$ in degrees $-c,\ldots,0$ restricting to $K_{\mathbf n}$ up to quasi-isomorphism. Its terms are sums of $L^{-j}$ with $0\le j\le c$.

Indeed a matrix entry $a+uv$ may be replaced by a block with rows $(a,u)$ and $(-v,1)$, padding the new row and column by zeros elsewhere. Eliminating the unit recovers the old matrix plus an identity summand. Iterate on the powers until entries are affine linear. Homogenize by $s$ to obtain matrices from sums of $L^{-1}$ to sums of $\mathcal O_Y$. Tensor the resulting two-term complexes. The identity summands removed on $U$ are contractible. The case $c=0$ is the empty tensor product.

\subsection{Lifting classes with supports}\label{sec:supports}

Take $r+1$ sections of $L^b$ including $s^b$, with no common zero on $Z$. Here $b$ can depend on the fixed pair $(U,T)$. Such sections exist by Section~\sref{graph} since $Z\cap V(s)$ has dimension at most $r-1$. On their generating locus the degree $m$ resolution of Section~\sref{separated} resolves $L^{bm}$. Globally take the same complex $C_m$ in degrees $-r,\ldots,0$, using exterior powers of the coherent kernel truncated at $r$. Its terms are sums of fixed coherent sheaves. Its augmentation is an isomorphism in the derived category near $Z$.

The objects
\[
 P_{\mathbf n,m}=\big(R\pi_*(J_{\mathbf n}\otimes C_m)\big)^\vee
\]
belong to $\langle G\rangle_{d+1}$ for one perfect $G$. The terms of $J_{\mathbf n}$ are locally free, so the ordinary tensor complex computes the derived tensor product. Its $c+r+1=d+1$ terms are sums from a fixed finite list. Filter by terms, apply $R\pi_*$, then dualize on $X$. Proper coherence and regularity make the resulting objects perfect. Take $G$ to be the sum of the duals of the derived pushforwards of the sheaves on this list, enlarging it over any finite set of pairs.

\begin{lemma}\label{lem:detection}
For $F\in\mathcal D$ let $\alpha\in H^q_T(U,K_{\mathbf n}\otimes F)$, using hypercohomology with supports. After forgetting supports on $U$, the class lifts from a map $P_{\mathbf n,m}[-q]\to F$ on $X$ for some $m$.
\end{lemma}

\begin{proof}
In fact by excision the supported group equals $H^q_T(W,J_{\mathbf n}\otimes L\pi^*F)$. This is the colimit over $m$ of
\[
 H^q_Z(Y,J_{\mathbf n}\otimes L\pi^*F\otimes L^{bm})
\]
under multiplication by $s^b$. Use the localization triangle for $Z$ and the usual colimit on $Y$ and $Y\setminus Z$. Filtered colimits commute with quasi-coherent cohomology on these quasi-compact quasi-separated schemes. The derived pullback is bounded since the regular base has uniform finite flat dimension.

Excision allows us to replace $L^{bm}$ by $C_m$ in the supported group. Forget supports and apply the projection formula. Perfect duality identifies the resulting class with a map $P_{\mathbf n,m}[-q]\to F$. On $U$ trivialize $L$ by $s$. Dualizing the augmentation tensored with $K_{\mathbf n}$ gives a map $K_{\mathbf n}^\vee\to P_{\mathbf n,m}|_U$. Precomposition with its shift recovers the original class with supports forgotten. Consequently every product of $d+1$ successive $G$-ghosts kills these images in ordinary hypercohomology on $U$.
\end{proof}

\subsection{A flag and its divisors}\label{sec:flag}

For a point $x$ let $H_x$ be the set of height-one points whose closures contain $x$, including $x$ itself when it has height one. We compare actual points, even if two local rings inside the function field happen to agree.

\subsubsection*{Avoidance}
If $H_y\subseteq H_x$, then $\mathcal O_{X,y}$ is a localization of $\mathcal O_{X,x}$. Indeed normality identifies each ring with the intersection of its height-one localizations in the common function field, giving $\mathcal O_{X,x}\subseteq\mathcal O_{X,y}$. Write an element of $\mathcal O_{X,y}$ as a coprime fraction in the factorial ring $\mathcal O_{X,x}$. A nonunit denominator at $y$ vanishes at some point of $H_y$. The numerator must then vanish at the same point of $H_x$, contradicting coprimality. Thus every such denominator is invertible at $y$.

If the heights are equal, the local rings coincide. Indeed, localizing at a prime strictly contained in the maximal ideal lowers the dimension. The inclusion $H_y\subseteq H_x$ identifies the corresponding height-one primes of this common local ring and is therefore a bijection.

Start at $Z_0=X$. Suppose the components of $Z_i$ have generic points $\eta$ of height $i$. Choose affine $U_\eta$ as in Section~\sref{local-graph} avoiding the other components and trivializing all earlier divisor bundles. Group these generic points by equality of $H_\eta$.

For each group choose an effective Cartier divisor avoiding its generic points and containing all components outside the group, together with every remainder $\overline{\{\eta\}}\setminus U_\eta$ for members of the group. Indeed each generic point $y$ of a closed set to be covered has greater height, or the same height and a different set $H_y$. By avoidance, $H_y$ contains a height-one point outside the common set. Sum the finitely many corresponding prime divisors, Cartier by regularity. An empty sum is allowed.

Define $Z_{i+1}$ as the common zero locus on $Z_i$, reduced. On each component only its own divisor cuts properly. The principal ideal theorem and catenarity of regular local rings give height $i+1$ for every new component. Each part of $Z_i\setminus Z_{i+1}$ lies in its chosen $U_\eta$. Stop with $Z_{d+1}=\varnothing$, padding empty stages if necessary.

\subsection{Transition maps}\label{sec:transitions}

Write $s_{i,\alpha}$ for the canonical sections of the divisors $D_{i,\alpha}$ cutting $Z_i$ from $Z_{i-1}$. For $1\le i\le d$ set
\begin{equation}\label{eq:row}
 K_{i,n}=\left[\bigoplus_\alpha\mathcal O(-nD_{i,\alpha})
       \xrightarrow{(s_{i,\alpha}^n)}\mathcal O\right],
 \qquad J_i(\mathbf n)=\bigotimes_{j=1}^i K_{j,n_j}.
\end{equation}
Here $J_0=\mathcal O$ and $K$ lies in degrees $-1,0$. The transition from $m\ge n$ is identity on degree zero and the diagonal of powers $s_{i,\alpha}^{m-n}$ on degree $-1$. For empty stages use the empty effective divisor with section one. The $J_i$ are on $X$, distinct from the extensions in Section~\sref{local-graph}.

\begin{lemma}[Transition lemma]\label{lem:transition}
For each $j$ there is a function $N_j$, nondecreasing in every argument, with $m_j=N_j(n_1,\ldots,n_j)\ge n_j$. These functions can be chosen so that for each $i$ and all positive indices the transition
\[
 J_i(\mathbf m)\longrightarrow J_i(\mathbf n)
\]
is zero in the derived category of $X\setminus Z_i$.
\end{lemma}

\begin{proof}
Induct on $i$, starting with $X\setminus Z_0=\varnothing$. Fix the earlier functions and write $v$ for the resulting transition on $J_{i-1}$, zero off $Z_{i-1}$. Near each point of $Z_{i-1}\setminus Z_i$, choose an affine open trivializing the row bundles and keeping one entry invertible. On its intersection with $Z_{i-1}$ every other entry $s_\beta$ vanishes, by the choice of divisors. Thus $v$ vanishes after inverting $s_\beta$. Since Hom between perfect complexes on an affine commutes with localization, some power of $s_\beta$ kills $v$ on the whole affine.

On this affine the row with exponent $n_i$ is quasi-isomorphic to its kernel in degree $-1$. Projecting away from the unit coordinate identifies the kernel with the free module on the remaining coordinates. In these bases the transition from $m_i$ to $n_i$ is diagonal with entries $s_\beta^{m_i-n_i}$. Its tensor with $v$ is therefore zero for all sufficiently large $m_i$. Choose finitely many such opens covering the stratum. Together with $X\setminus Z_{i-1}$ they give a cover of $X\setminus Z_i$ independent of the exponents.

For each $\mathbf n=(n_1,\ldots,n_i)$ choose a bound $e(\mathbf n)\ge n_i$ sufficient on this entire cover. Replace it by $\max_{\mathbf t\le\mathbf n}e(\mathbf t)$ over positive tuples. This gives a monotone last coordinate which, together with the preceding functions, defines a triangular map $N$ on $i$-tuples.

Let the cover have $a$ members, using one empty open if necessary. Iterate the entire map $N$ exactly $a$ times. Each transition in the composite from $N^a(\mathbf n)$ to $\mathbf n$ is zero on every member of the cover. Assign a different open to each transition. By the localization triangle, a map zero on an open factors through derived sections of its target supported on the closed complement. Applying each preceding support functor to the next factorization gives a factorization of the composite through support in the intersection of all the complements. This intersection is empty. The iterated coordinates still depend only on their respective prefixes, and the earlier vanishing statements persist under composition.
\end{proof}

\subsection{A global test}\label{sec:blocks}

For each $0\le i\le d$ and each component with generic point $\eta$ of $Z_i$, use $T=Z_i\cap U_\eta$ and the first $i$ rows in local frames on $U_\eta$. Apply Sections~\sref{local-graph} and \sref{supports} with $c=i$. Sum the resulting finitely many test objects into a single perfect $G$. Let $u:F\to F'$ be a block of $d+1$ successive $G$-ghosts in $\mathcal D$. Put $V'_i=X\setminus Z_{i+1}$. Then the map
\begin{equation}\label{eq:block}
 F\otimes J_i(\mathbf m)\longrightarrow F'\otimes J_i(\mathbf n)
\end{equation}
induced by $u$ and the transition is zero on all cohomology sheaves over $V'_i$.

Indeed off $Z_i$ the transition already vanishes by Lemma~\ref{lem:transition}. On $U_\eta$ first apply the transition alone. Its restriction away from $T$ is zero. Hence on hypercohomology its image comes from classes with support in $T$ by the localization sequence. The block $u$ kills these images by Section~\sref{supports}. On this affine open, vanishing on hypercohomology is vanishing on the cohomology sheaves. The opens in question cover $V'_i$ together with $X\setminus Z_i$.

The case $i=0$ uses only the graph and has no indices. The case $i=d$ uses $V'_d=X$.

\section{A filtration for the general upper bound}\label{group:pairing}
\subsection{Gluing truncations}\label{sec:gluing}

Use the stable $\infty$-category $D_{\rm qc}(X)$ for functorial fibres, filtrations and derived limits. All inverse limits below are taken in this category. Write $j_i:V'_i\hookrightarrow X$ and $R_i=Rj_{i*}$.

For bounded $F$ construct increasing filtrations $T_s^i(F)$ with natural arrows $\tau_{\le s}F\to T_s^i(F)\to F$. Begin with $T_s^d(F)=\tau_{\le s}F$. Descending in $i$, put $K_n=K_{i+1,n}$ and
\[
 C_s=\operatorname{Rlim}_n T_s^{i+1}(F\otimes K_n).
\]
Define $T_s^i(F)$ by the homotopy pullback
\begin{equation}\label{eq:gluing}
 R_i\tau_{\le s}(j_i^*F)
 \longrightarrow R_i j_i^* C_s\longleftarrow C_s .
\end{equation}
The left arrow is the pushforward of the open restriction of $\tau_{\le s}F\to C_s$, obtained using the units $\mathcal O\to K_n$ and induction. The right arrow is the restriction unit. This supplies the comparison from $\tau_{\le s}F$. The restriction of the pullback to $V'_i$ is ordinary truncation.

\subsubsection*{Why it recovers the entire object}
Write $C=\operatorname{Rlim}_n(F\otimes K_n)$. By the row triangles and exactness of derived limits, the fibre of $F\to C$ is the finite sum of
\[
 M_\alpha=\operatorname{Rlim}_n F(-nD_{i+1,\alpha}).
\]
For $D=D_{i+1,\alpha}$ with section $s_D$, the map $M_\alpha(-D)\xrightarrow{s_D}M_\alpha$ is an equivalence. Indeed tensoring by a line bundle commutes with limits, and this map comes from dropping the first term of the tower. If $k:X\setminus D\hookrightarrow X$, Cartier localization gives
\[
 Rk_*k^*M_\alpha\simeq\operatorname{colim}_{h\ge0}M_\alpha(hD)\simeq M_\alpha .
\]
The first identification can be checked on affines trivializing the bundle, where it is ordinary localization. Since $X\setminus D\subseteq V'_i$, the unit into $R_i j_i^*$ is an equivalence on each $M_\alpha$. Comparing fibres shows that $F$ is the pullback of $R_i j_i^*F\to R_i j_i^*C\leftarrow C$. This argument never interchanges open restriction with an inverse limit.

Comparison with this pullback gives $T_s^i(F)\to F$. If $F$ has cohomology in $[p,q]$, the filtration is zero for $s<p-(d-i)$ and full for $s\ge q$, by induction using the amplitude $[-1,0]$ of each row.

\subsection{Vanishing on the graded pieces}\label{sec:graded-pieces}

Write $\operatorname{gr}_s$ for the cofibre from index $s-1$ to $s$. The graded object of $T^i(F)$ has cohomology in degrees at least $s$. This follows by descending induction from Section~\sref{gluing}, since taking a graded piece commutes with limits in a stable category, and lower bounds are preserved by fibres, derived limits, derived open pushforward and restriction.

\begin{lemma}\label{lem:graded}
For the block $u$ in Section~\sref{blocks},
\[
 \operatorname{gr}_s T^0(u)=0\qquad\text{for every }s .
\]
\end{lemma}
\begin{proof}
Put $I=\mathbf N_{>0}^{\mathrm{op}}$. At stage $i$ work in $\operatorname{Fun}(I^i,D_{\rm qc}(X))$ with its pointwise t-structure. Write
\[
 H_{\mathbf n}=F\otimes J_i(\mathbf m),\qquad
 H'_{\mathbf n}=F'\otimes J_i(\mathbf n),\qquad
 m_j=N_j(n_1,\ldots,n_j).
\]
We prove by descending induction that the map on $\operatorname{gr}_s T^i$ induced by $H\to H'$ in Section~\sref{blocks} is zero in the homotopy category of diagrams. At $i=d$ these graded pieces lie in the heart shifted to degree $s$. A map there is zero if it is pointwise zero, as it is by Section~\sref{blocks}. At each earlier step the same argument applies to the graded open terms before pushforward.

For the other terms set $K_h=K_{i+1,h}$ and
\[
 A_{\mathbf n,h}=\operatorname{gr}_s T^{i+1}(H_{\mathbf n}\otimes K_h),
\]
and define $A'$ using $H'$. Put $k=N_{i+1}(\mathbf n,h)$. The map
$A_{\mathbf n,k}\to A_{\mathbf n,h}\to A'_{\mathbf n,h}$
is zero as a map of $I^{i+1}$-diagrams by induction. After taking the limit in $h$, the first arrow is an equivalence. Indeed, for fixed $\mathbf n$ and any $t$, the indices with $k\ge t$ form a nonempty tail, hence a contractible category. This gives the limit comparison for each $\mathbf n$. Monotonicity in all indices makes it natural in $\mathbf n$, hence an equivalence of $I^i$-diagrams. The map on $\operatorname{gr}_s C$ is therefore zero in this diagram category.

\noindent\emph{The gluing homotopy.}\enspace
Before pushforward, the graded data are an open diagram $U$, a diagram $B$ on $X$ and an arrow $U\to j_i^*B$. For the target write $U',B'$. We have $U$ concentrated in degree $s$ and $j_i^*B'$ in degrees at least $s$. Thus for $q>0$ the pointwise t-structure gives
\[
 \pi_q\operatorname{Map}(U,j_i^*B')
 =\operatorname{Hom}(U[q],j_i^*B')=0 .
\]
This mapping space is discrete. After homotoping both vertex maps to zero, the compatibility becomes a loop at zero in this space. Every such loop is nullhomotopic, so the map of triples is zero. Applying the pushforward functors and forming the homotopy pullback proves the induction step. At $i=0$ there are no indices left, giving the claim.
\end{proof}

\subsection{The pairing filtration}\label{sec:pairing}

Fix a perfect $P$ on $X$. Filter its dual by $B_b(P)=(\tau_{\ge-b}P)^\vee$. All truncations are perfect by regularity. Combine this with the filtration in Section~\sref{gluing} by total index,
\begin{equation}\label{eq:pairing}
 L_s^i(P,F)=\operatorname{hocolim}_{a+b\le s}
           B_b(P)\otimes T_a^i(F) .
\end{equation}
Use finite ranges from a zero term to a full term. Its graded piece at $s$ is
\[
 \bigoplus_{a+b=s}(H^{-b}P)^\vee[-b]\otimes
                 \operatorname{gr}_a T^i(F).
\]
Indeed each new square contributes the tensor of the two cofibres by exactness in each variable. Derived internal Hom from a coherent sheaf preserves lower bounds, so this graded piece starts in degree $s$. Write $\mathcal F_s^i(P,F)$ for the image of $H^0R\Gamma(X,L_s^i(P,F))$ in $\operatorname{Hom}(P,F)$. All graded pieces with $s>0$ have zero $H^0$ after $R\Gamma$, so $\mathcal F_0^i(P,F)$ is the entire group. At $i=0$ a block induces zero on each graded piece by Lemma~\ref{lem:graded}. Exactness for the triangle of successive filtration terms then shows that the block carries $\mathcal F_s^0(P,F)$ into $\mathcal F_{s-1}^0(P,F')$.

\subsubsection*{The other endpoint}
We prove by descending induction that the following map is zero whenever $n>s+d$.
\begin{equation}\label{eq:vanish}
 H^n R\Gamma(X,L_s^i(P,F))\longrightarrow
 H^n R\Gamma(X,P^\vee\otimes F).
\end{equation}
After restriction to $V'_i$ the source group vanishes in this range. Indeed the second filtration there is ordinary truncation. For coherent $M$ and quasi-coherent $N$, the sheaf $\mathcal E\!xt^j(M,N)$ is supported on the locus where $M$ has projective dimension at least $j$. For $j>0$ this locus is closed by openness of local freeness of the $(j-1)$st syzygy, counting $M$ as the zeroth. All its points have height at least $j$ by regularity, so its dimension is at most $d-j$. The local-to-global Ext spectral sequence and~\stacks{02UZ} give $\operatorname{Ext}^{>d}(M,N)=0$, also on the open. Thus each graded piece at index $t\le s$ has hypercohomology zero above $t+d$ there, and the assertion follows by finite extensions.

This proves the induction at $i=d$. Otherwise a class in the source lifts to hypercohomology supported on $Z_{i+1}$ by the localization sequence. We analyze that lift next.

\subsection{Finite thickenings}\label{sec:thickening}

Put $Z=Z_{i+1}$ with reduced ideal $\mathcal I$ and $Q_m=\mathcal O_X/\mathcal I^m$. Fix a bounded coherent complex representing $P$~\stacks{08E0} and form the ordinary termwise quotient $P_m=P/\mathcal I^mP$. We claim that, compatibly with $b$,
\begin{equation}\label{eq:support}
 \operatorname{colim}_m B_b(P_m)\simeq R\underline{\Gamma}_Z B_b(P).
\end{equation}
The canonical comparison from derived to ordinary tensor product gives
\[
 (\tau_{\ge-b}P)\otimes^{\mathbf L}Q_m\longrightarrow \tau_{\ge-b}(P_m),
\]
since ordinary quotient commutes with the cokernel at the truncation boundary. Dualizing gives $B_b(P_m)\to R\mathcal H\!om(Q_m,B_b(P))$, natural in $b,m$. Precomposition with $\mathcal O_X\to Q_m$ recovers the map induced by $P\to P_m$. Thus the comparison respects forgetting support, since the colimit of the internal Hom terms computes local cohomology~\stacks{0BJD}.

\subsubsection*{The comparison cones}
Work on an affine with ideal $I$. For a coherent term $M$ take $0\to K\to E\to M\to0$ with $E$ finite free. For fixed $n$, Artin--Rees gives $K\cap I^mE\subseteq I^nK$ for $m$ sufficiently large. Thus the transition
\[
 \operatorname{Tor}_1(M,Q_m)= (K\cap I^mE)/I^mK
 \longrightarrow \operatorname{Tor}_1(M,Q_n)
\]
is zero. Dimension shifting gives the same conclusion for all positive Tor degrees. Thus each system is pro-zero, meaning every index receives a zero transition from some later index. The cohomology systems of the comparison cones before dualizing are therefore pro-zero, first for single terms and then by the finite filtration by terms. In an extension of two pro-zero systems, composing transitions killing the quotient and then the subobject kills the extension.

The cones are uniformly bounded by regularity. In the hyper-Ext spectral sequence for their duals, the groups obtained by applying $\operatorname{Ext}^p(-,\mathcal O)$ to these cohomology systems have zero filtered colimit. The spectral sequences have a common finite range, so exactness of filtered colimits proves the claim.

\subsubsection*{Returning to the pairing}
Since $Q_m$ is perfect, the support formula commutes with tensoring by the other factor. It also commutes with finite colimits. The complexes $P_m$ have a common finite range of terms, so the claim gives
\[
 R\underline{\Gamma}_Z L_s^i(P,F)
 \simeq\operatorname{colim}_m L_s^i(P_m,F).
\]
By compactness of $\mathcal O_X$~\stacks{09M0}, the supported lift in Section~\sref{pairing} comes from $H^nR\Gamma(X,L_s^i(P_m,F))$ for some $m$. Projection to the $m$th term in the limit in Section~\sref{gluing} maps this class to the corresponding group for $L_s^{i+1}(P_m,F\otimes K_{i+1,m})$. Its image in the full pairing there vanishes by induction.

On full pairings this projection is induced by $\mathcal O_X\to K_{i+1,m}$. In local frames each $s_{i+1,\alpha}^m$ belongs to $\mathcal I^m$, so the corresponding multiplication on $P_m$ vanishes termwise. Dualizing and twisting shows that the first arrow in the row triangle tensored with $P_m^\vee$ is zero. Hence the unit on full pairings is split injective, also after tensoring with $F$. It follows that the class for $P_m$ maps to zero in its full pairing. Precomposing with $P\to P_m$ gives the required vanishing for $P$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:bound}]
In~\eqref{eq:vanish} at $i=0$ take $s=-d-1$ and $n=0$. Then $\mathcal F_{-d-1}^0(P,F)=0$. Starting at $1_P\in\mathcal F_0^0(P,P)$, apply $d+1$ blocks of $d+1$ ghosts each. Their composite is zero, so Lemma~\ref{lem:evaluation} gives $\rho(X)\le(d+1)^2-1$.
\end{proof}

\section{An inverse limit of double covers}\label{group:tower}
\subsection{The branch divisors}\label{sec:tower}

Fix $d\ge1$ and put $r=d^2+2d$. We construct an integral separated regular Noetherian scheme $X_d$ of dimension $d$ with an ample line bundle and $\rho(X_d)=r$. Each candidate generator descends to a finite stage. A later double cover carries a bundle from which $r$ successive ghosts for that generator have nonzero composite.

Write $S=(\mathbb P^1)^d$ with coordinates $[X_j:Y_j]$ for $1\le j\le d$. Put $H=\mathcal O_S(1,\ldots,1)$. Define sections $x_i$ of $H$ by
\[
 \prod_{j=1}^d(X_j+uY_j)=\sum_{i=0}^d x_i u^i.
\]
The sections have no common zero. Over an algebraic closure, each nonzero binary form of degree $d$ factors into linear forms, uniquely up to scalars and permutation. Thus the proper map $S\to\mathbb P^d$ is surjective with finite fibres, hence finite. Write $H$ also for its pullbacks, and $(a)$ for tensoring with $H^a$.

\subsubsection*{The tower}
Begin with $k_0=\mathbb Q$ and $W_0=S_{k_0}$. At step $n$ set
\begin{equation}\label{eq:degree}
 D_n=\sum_{i<n}N_i,\qquad N=N_n=(n+2)(1+D_n)^2 .
\end{equation}
Form $k_{n+1}$ by adjoining $(d+1)^2$ independent variables $a_{ij}$ to $k_n$, taking a fresh matrix each time. On $W_n$ after extension to $k_{n+1}$ take
\[
 A_i=\sum_{j=0}^d a_{ij}x_j^N,\qquad f=\sum_{i=0}^d A_i^2 .
\]
Let $W_{n+1}$ be the double cover $z^2=f$ in the total space of $H^N$. The matrix is invertible, so the $A_i$ have no common zero. The cover is finite flat over $W_n\times_{k_n} k_{n+1}$ with algebra $\mathcal O\oplus H^{-N}$. Put $k=\bigcup_n k_n$ and $X_d=\varprojlim W_n$. All transitions are affine. Extending every stage to $k$ gives the same limit, since each finite set of scalars lies in some $k_n$.

\subsubsection*{Direct upper bound}
Once we establish regularity, Noetherianity, dimension $d$ and ampleness of $H$ on $X_d$, the following argument gives the upper bound. The $x_i$ generate $H$. Put $K=\ker(\mathcal O_{X_d}^{d+1}\to H)$ and
\[
 G_*=\bigoplus_{i=0}^d
 \left(\bigwedge^i K\oplus(\bigwedge^i K)^\vee\right).
\]
The homogeneous Koszul resolutions in Section~\sref{separated} and their duals place every $H^m$, $m\in\mathbb Z$, in $\langle G_*\rangle_{d+1}$. These powers together generate $D(X_d)$ in $d+1$ layers by Olander's theorem~\cite[Theorem~4]{Ol}. Regrouping gives $\rho(X_d)\le(d+1)^2-1=r$.

\subsection{Regularity and Noetherianity}\label{sec:regular-limit}

Suppose $W_n$ is smooth over $k_n$. With the $a_{ij}$ still variables, restrict to invertible matrices. In a local frame the parameter derivatives of $z^2-f$ are $-2A_i x_j^N$, which cannot all vanish. The total hypersurface is thus smooth over $W_n$ and regular. Passing to the generic parameter fibre preserves regularity by localization. Since $k_{n+1}$ is perfect, $W_{n+1}$ is smooth over it.

The double cover algebra and projection formula give, over any later field, for the map $p_n:W_n\to S$,
\begin{equation}\label{eq:splitting}
 p_{n*}\mathcal O_{W_n}=\bigoplus_{I\subseteq\{0,\ldots,n-1\}} H^{-a_I},
 \qquad a_I=\sum_{i\in I}N_i\le D_n .
\end{equation}
Only the unit summand has global sections, even over an algebraic closure. Thus $W_n$ is geometrically connected and smooth, hence geometrically integral. Finiteness over $S$ gives projectivity and dimension $d$.

\subsubsection*{The prime ideal argument}
Over a standard affine of $S$ use the chart rings $R_n$ over the varying fields $k_n$ and put $R=\bigcup_n R_n$. Each transition is faithfully flat. For a prime $\mathfrak q\subset R_n$, the ring $C=(R_n/\mathfrak q)\otimes_{k_n} k_{n+1}$ is a localization of a polynomial ring over a domain, with
\[
 \operatorname{Frac} C=\kappa(\mathfrak q)(a_{ij}).
\]
The fresh parameters are independent over $\kappa(\mathfrak q)$. In a local frame some $x_j$ is nonzero there, so the $A_i$ extend to a linear coordinate system in the parameters. Since $d+1\ge2$, the polynomial $\sum_i A_i^2$ has a smooth zero at a nonzero isotropic vector over $\overline{\kappa(\mathfrak q)}$. Thus it has a factor of multiplicity one after that extension and cannot be a square in $\operatorname{Frac} C$. The algebra $C[z]/(z^2-f)$ is free over $C$, so embeds in its generic fibre, a field. Hence $\mathfrak qR_{n+1}$ itself is prime.

For $\mathfrak p\in\operatorname{Spec}R$ write $\mathfrak p_n=\mathfrak p\cap R_n$. By going down the heights are nondecreasing and bounded by $d$. Once they stabilize at $h$, the prime $\mathfrak p_nR_{n+1}$ has height at least $h$ and is contained in $\mathfrak p_{n+1}$, so they coincide. Thus $\mathfrak p=\mathfrak p_nR$ for large $n$. All primes are finitely generated and $R$ is Noetherian by Cohen's criterion. Going down for $R_n\to R$ gives $\dim R_{\mathfrak p}\ge h$. The $h$ generators of the maximal ideal of the regular local ring $(R_n)_{\mathfrak p_n}$ still generate $\mathfrak p R_{\mathfrak p}$. Hence dimension and embedding dimension both equal $h$.

\subsection{Descent and reflection of generation}\label{sec:descent}

We now base change every $W_n$ to the fixed field $k$, retaining the notation $W_n$. The map $X_d\to S_k$ is integral and surjective, so $X_d$ is separated of dimension $d$. The standard affine opens of $S_k$ pull back to affine nonvanishing loci of sections of $H$, giving ampleness~\stacks{01Q3}. The chart rings are domains with a common generic point. Thus $X_d$ is integral, and the upper bound in Section~\sref{tower} applies.

Each stage doubles the function field degree, so $k(X_d)$ is an infinite algebraic extension of $k(S)$. The splitting~\eqref{eq:splitting} and passage to the limit over the finite affine cover give $\Gamma(X_d,\mathcal O)=k$. Any field of definition maps into $k$. Finite algebra generators on affine charts over that field would also suffice over $k$, contradicting the function field calculation.

Fix $G\in D(X_d)$. By regularity and~\stacks{09RF}, it descends to a perfect complex on some $W_m$. Use $G$ also for this object and its pullbacks. If a finite-stage object $E$ pulls back to an object of $\langle G\rangle_r$ on $X_d$, the construction descends to a sufficiently late stage. Indeed, descend the finitely many maps successively, form their cones, and descend the isomorphisms, inverses and retractions. The finitely many identities hold simultaneously after increasing the stage, by continuity of Hom groups.

\subsubsection*{Bundles reflecting generation}
Write $Y=W_{n+1}$, $W=W_n$ and $\pi:Y\to W$. Let $V=\bigwedge^\bullet k^{d+1}$ as an ungraded vector space. With $\gamma_i$ exterior multiplication by $e_i$ plus contraction by $e_i^\vee$, we have
\[
 T=\sum_{i=0}^d A_i\gamma_i,\qquad T^2=f\,1_V .
\]
The $\gamma_i$ square to one and anticommute in distinct indices. Define $P_\pm$ on $Y$ by the action $z\mapsto\pm T$ on $V\otimes\mathcal O_W$, globally given by $H^{-N}\otimes V\to V\otimes\mathcal O_W$. Where $A_i$ is a unit, the wedges omitting $e_i$ and their $T$-images form a basis over the base, since the components containing $e_i$ give the missing wedges times $\pm A_i$. The omitted-index wedges thus form a basis over the cover algebra. In particular $P_\pm$ are bundles of rank $2^d$.

By the projection formula the exact functor $\pi_*(P_+\otimes-)$ sends $\pi^*E$ to $E^{\oplus 2^{d+1}}$. Applying it to a construction of $\pi^*E$ in $r$ layers of $\pi^*G$ and taking a summand gives $E\in\langle G\rangle_r$ on $W$. Iterating back from the stage of descent proves that failure at one stage persists on $X_d$. Only the finite construction needs to descend. No preservation of ghosts under pullback is required.

\section{A sequence of ghosts with nonzero composite}\label{group:obstruction}
\subsection{Two types of arrows}\label{sec:extension}

On $W_m$ we claim that multiplication $s_G:G\to G(b)$ by some nonzero section $s$ of $H^b$, $b\ge0$, pulled back from $\mathbb P^d$, factors through a finite sum of shifts of $\mathcal O(c)$ for a single integer $c$.

At the generic point $G$ is isomorphic to a finite sum $L$ of shifts of $\mathcal O$. This isomorphism extends over a dense open whose complement has proper closed image in $\mathbb P^d$ by finiteness and dimension. Choose a nonzero homogeneous form $t$ of degree $a>0$ vanishing on that image. By Section~\sref{boundary} the two inverse maps over the nonvanishing locus lift, after clearing denominators, to
\[
 G\xrightarrow{\alpha} L(pa),\qquad L\xrightarrow{\beta} G(p'a)
 \qquad(p,p'\ge0).
\]
On that locus $\beta(pa)\alpha=t^{p+p'}1_G$. Multiplying by $t^u$ for some $u\ge0$ gives equality globally in the corresponding twist. Take $s=t^{p+p'+u}$, $b=a(p+p'+u)$ and $c=pa$. The factorization pulls back to every later stage.

\subsubsection*{The extension arrow}
For either sign $\epsilon=\pm1$ there is an exact sequence
\begin{equation}\label{eq:extension}
 0\to P_{-\epsilon}(-N)\xrightarrow{z-\epsilon T}
 V\otimes\mathcal O_Y\longrightarrow P_\epsilon\to0 .
\end{equation}
In a local frame the last map sends $x+zy$ to $x+\epsilon Ty$. Its kernel consists of $(z-\epsilon T)y$, with $z$ acting on $y$ by $-\epsilon T$. The sequence splits after pushforward along $\pi$ by the constant summand. Its connecting morphism therefore pushes to zero.

Choose $n\ge m$ so large that, with $D=D_n$ and $\ell=2(D+1)$,
\[
 \ell>D+rb+|c|+1,\qquad N>2\ell(d+1)+rb .
\]
This is possible since $D_n\to\infty$ and $N_n/(1+D_n)\to\infty$ by Section~\sref{tower}. Put $u_i=x_i^{N-2\ell}$ for $1\le i\le d$. For the $i$th extension twist the connecting map by $\ell$ and multiply by $u_i$, obtaining
\[
 P_\epsilon(\ell)\to P_{-\epsilon}(\ell-N)[1]
       \xrightarrow{u_i}P_{-\epsilon}(-\ell)[1].
\]
Its pushforward remains zero, including after any twist from the base.

\subsection{Counting the ghosts}\label{sec:chain}

Write a twist from $S$ by its multidegree. A block consists of $d$ scalar multiplications on $P_\epsilon$, starting at multidegree $(-\ell,\ldots,-\ell)$ and changing one coordinate at a time to $+\ell$. Use the section $X_j^{2\ell}$ for the $j$th coordinate. Their product is $x_0^{2\ell}$.

Start with $P_+(-\ell)$. Use $d+1$ blocks and between consecutive blocks insert the $d$ extension arrows from Section~\sref{extension}, changing sign and shifting subsequent arrows by one each time. This gives $d(d+1)+d=r$ arrows. Replace the $j$th arrow $v:M\to M'$ by
\[
 M((j-1)b)\xrightarrow{s} M(jb)\xrightarrow{v(jb)} M'(jb).
\]

\subsubsection*{Verification}
For any $\alpha:G[h]\to M((j-1)b)$, naturality gives $s\alpha=\alpha(b)s_G[h]$. Thus $s\alpha$ factors through a finite sum of shifts of $\mathcal O(c)$. It suffices that $v(jb)$ kill maps from all such shifts. For extension arrows this follows by adjunction since $\mathcal O(c)$ comes from $W$ and $\pi_*v(jb)=0$.

For multiplication arrows, twist by $jb-c$ and push to $S$. Since $\pi_*P_\epsilon=V\otimes\mathcal O_W$, the coordinate degrees on the summand indexed by $I$ in Section~\sref{regular-limit} satisfy
\[
\begin{aligned}
 \ell+jb-c-a_I &\ge\ell-|c|-D\ge0,\\
 -\ell+jb-c-a_I &\le-\ell+rb+|c|\le-2 .
\end{aligned}
\]
By K\"unneth~\stacks{0BEC} and the cohomology of $\mathbb P^1$, each summand before the common shift has cohomology only in the degree counting its negative coordinates. Multiplication preserves the summand index and lowers this degree by one, so induces zero on cohomology. Every modified arrow is a $G$-ghost.

\subsubsection*{The candidate composite}
Set $q=2\ell+rb$ and $\epsilon_i=(-1)^i$. Twisting the entire composite by $\ell$ gives a class in $\operatorname{Ext}^d_Y(P_+,P_{\epsilon_d}(q))$. Its scalar multiplier is
\begin{equation}\label{eq:scalar}
 w=x_0^{2\ell(d+1)}s^r\prod_{i=1}^{d}x_i^{N-2\ell},
 \qquad \deg w=dN+q .
\end{equation}
Indeed $2\ell(d+1)+rb+d(N-2\ell)=dN+q$.

\begin{example}[Dimension one]\label{ex:curve}
Take $d=1$, $G=\mathcal O$, $s=1$ and $b=c=0$. For $n=1$ we get $D=2$, $\ell=6$ and $N=27$. The three arrows give $w=x_0^{24}x_1^{15}$ of degree $39=27+12$, outside $(x_0^{27},x_1^{27})$. The following argument handles arbitrary $G$ by choosing $n$ as in Section~\sref{extension}.
\end{example}

\subsection{Nonvanishing of the composite}\label{sec:nonvanishing}

Put $K_i=P_{\epsilon_i}(-iN)$ and $F_i=V\otimes\mathcal O_Y(-iN)$. For $0\le i<d$, \eqref{eq:extension} gives short exact sequences
\[
 0\to K_{i+1}\to F_i\to K_i\to0.
\]
The composite in Section~\sref{chain} is the image of the scalar map $w:K_d\to B=P_{\epsilon_d}(q)$ under the successive connecting homomorphisms into $\operatorname{Ext}^d(K_0,B)$. Indeed multiplication by scalar sections commutes with every twisted connecting map by naturality. Moving them all to the end leaves exactly the spliced sequences above.

For $j>0$ we have $\operatorname{Ext}^j_Y(F_i,B)=0$. Indeed after pushing to $S$ all twists are $q+iN-a_I\ge q-D\ge0$ by Section~\sref{regular-limit}. In the first connecting map
\[
 \operatorname{Hom}(K_d,B)\longrightarrow
 \operatorname{Ext}^1(K_{d-1},B)
\]
the kernel consists of the restrictions of maps $F_{d-1}\to B$. For $j>0$ the same vanishing on either side of the connecting map gives an isomorphism
\[
 \operatorname{Ext}^j(K_{i+1},B)\xrightarrow{\sim}\operatorname{Ext}^{j+1}(K_i,B).
\] Hence a zero composite would force $w$ to extend across $K_d\hookrightarrow F_{d-1}$.

Such an extension is a matrix $M$ of sections of $H^{q+(d-1)N}$ on $W$. The inclusion is given by $z-\epsilon_{d-1}T$. Since $z$ acts on the target by $\epsilon_d T$, restriction gives
\begin{equation}\label{eq:matrix}
 \epsilon_d T M-\epsilon_{d-1}M T = w\,1_V .
\end{equation}
Every entry on the left of~\eqref{eq:matrix} belongs to $(A_0,\ldots,A_d)=(x_0^N,\ldots,x_d^N)$ in the section ring. Hence so would $w$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:sharp}]
Let $p:W\to\mathbb P^d$ be the finite map. Normality of $\mathbb P^d$ makes the field trace regular, and the degree is invertible in characteristic zero. The normalized trace $p_*\mathcal O_W\to\mathcal O_{\mathbb P^d}$ is therefore a linear retraction of the unit. It fixes the pullback of $w$ after twisting, and by the projection formula sends each $x_i^N$ times a coefficient to $x_i^N$ times its trace. This would give $w\in(x_0^N,\ldots,x_d^N)$ in the polynomial ring.

Yet $w\ne0$, and each monomial has $x_0$-exponent at most $2\ell(d+1)+rb<N$ and $x_i$-exponent at most $N-2\ell+rb<N$ for $i>0$. This contradiction proves nonvanishing. By Lemma~\ref{lem:ghost} the source $P_+(-\ell)$ lies outside $\langle G\rangle_r$ at this stage. By Section~\sref{descent} its pullback still lies outside on $X_d$. Since $G$ was arbitrary, $\rho(X_d)\ge r$. Together with Section~\sref{tower} this proves equality.
\end{proof}

\end{document}